\documentclass[11pt]{amsart}

\usepackage{amsmath,amssymb,amsfonts,amsthm,url,graphicx,enumitem,xcolor,bm,hyperref}
\hypersetup{colorlinks=true,citecolor=darkblue,linkcolor=darkblue,urlcolor=darkblue,
 pdftitle={Presburger arithmetic with irrational scalars},pdfauthor={Igor Pak}}
\definecolor{darkblue}{rgb}{0.0,0,0.7}
\newcommand{\darkblue}{\color{darkblue}}
\definecolor{darkred}{rgb}{0.68,0,0}

\definecolor{darkgreen}{rgb}{0,.28,0}

\definecolor{magenta}{rgb}{.36, 0, .36}

\newcommand{\defn}[1]{\emph{\darkblue #1}}

\setlist[enumerate]{
	label=\textnormal{({\roman*})},
	ref={\roman*}}

\makeatletter
\def\th@plain{%
	\thm@notefont{}
	\itshape 
}
\def\th@definition{%
	\thm@notefont{}
	\normalfont 
}
\makeatother

\newtheorem{thm}{Theorem}[section]
\newtheorem{lemma}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{prop}[thm]{Proposition}

\theoremstyle{definition}
\newtheorem{rem}[thm]{Remark}

\numberwithin{figure}{section}
\numberwithin{equation}{section}

\let\dotaccent\.
\def\.{\hskip.06cm}
\def\ts{\hskip.03cm}

\def\zz{\mathbb Z}
\def\nn{\mathbb N}
\def\rr{\mathbb R}
\def\qqq{\mathbb Q}
\def\Z{\zz}
\def\N{\nn}
\def\R{\rr}
\def\Q{\qqq}
\def\OO{\mathcal O}
\newcommand{\classP}{\mathsf{P}}
\newcommand{\NP}{\mathsf{NP}}
\newcommand{\coNP}{\mathsf{coNP}}
\newcommand{\PH}{\mathsf{PH}}
\newcommand{\NEXP}{\mathsf{NEXP}}
\newcommand{\DS}{\mathsf{DSPACE}}
\newcommand{\DT}{\mathsf{DTIME}}
\newcommand{\EX}{\mathsf{EXPSPACE}}
\newcommand{\PS}{\mathsf{PSPACE}}
\newcommand{\ph}{\Sigma_2^{\mathsf P}}
\newcommand{\Tr}{\operatorname{Tr}}

\newcommand{\fracp}[1]{\{#1\}}
\newcommand{\htf}{\operatorname{ht}}
\newcommand{\Read}{\operatorname{Read}}
\newcommand{\Bad}{\operatorname{Bad}}
\newcommand{\Step}{\operatorname{Step}}
\newcommand{\Next}{\operatorname{Next}}

\title[Presburger arithmetic with irrational scalars]
{Presburger arithmetic with irrational scalars}
\author[Igor Pak]{Igor Pak}
\address[Igor Pak]{Department of Mathematics, UCLA, Los Angeles, CA 90095.}
\email{\texttt{pak@math.ucla.edu}}
\date{December 22, 2026}

\begin{document}

\begin{abstract}
We study the effect of allowing a fixed irrational scalar in Presburger
arithmetic.  For a quadratic irrational and every fixed~$r\ge3$, the
truth problem with~$r$ alternating quantifier blocks is
$(r-1)$-EXPSPACE-complete.  With at most~$cr$ variables and at most~$cr$
inequalities it is $(r-2)$-EXPSPACE-complete, for a sufficiently
large constant~$c$.  With a bounded number of inequalities we prove
PSPACE-hardness with five variables in three blocks and with four
variables in four blocks.  Both variable bounds are optimal for fixed
prefixes unless \ts $\PS=\ph$.  For a nonquadratic irrational,
the prefix \ts $\exists^2\ts\forall^{14}\ts\exists^3$ \ts suffices for
undecidability.  This proves Conjecture~8.1 of Hieronymi, Nguyen and Pak.
\end{abstract}

\maketitle

\vskip-1.5cm

\section{Introduction}\label{s:intro}

\subsection{Foreword}
One way to measure the expressive power of a language is to ask how
many variables are needed to describe a computation.  Consider, for
example, the prefix
\begin{equation}\label{eq:five}
 \exists\ts t \quad \forall\ts p,q \quad \exists\ts h,k\ts.
\end{equation}
Allow a bounded number of linear inequalities, joined by arbitrary
Boolean operations.  All five variables range over the integers.
The \defn{truth problem} asks whether the resulting sentence is true.
For complexity notation and definitions, see Section~\ref{s:CS}.

With integer coefficients the problem is $\NP$-complete, already
for ten inequalities~\cite[Thm~1.1]{NP}.  Allowing coefficients
in \ts $\Z[\sqrt2]=\{a+b\sqrt2:a,b\in\Z\}$ \ts makes the problem
$\PS$-hard for a suitable constant bound on the number of inequalities
(Theorem~\ref{hard}, first row).  Deleting any one of the five
variables from the prefix puts the problem in the second level of
the polynomial hierarchy (Theorem~\ref{upper}).  Indeed, deleting~$t$
leaves \ts $\forall^2\exists^2$, \ts giving the bound
\ts $\Pi_2^{\mathsf P}$ \ts by part~(i).  The other deletions leave
\ts $\exists\forall\exists^2$ \ts or \ts $\exists\forall^2\exists$,
\ts giving the bound \ts $\ph$ \ts by part~(ii).

What can one do with an irrational coefficient?  The two inequalities
\[
 y\ \le\ \alpha x\ <\ y+1
\]
specify the integer part \ts $y=\lfloor\alpha x\rfloor$.  Thus we can use
good rational approximations to~$\alpha$ \ts to select an infinite
sequence of positions.  For a quadratic irrational we can use powers of a
single number~$\rho>1$ \ts satisfying \ts $\rho+1/\rho\in\Z$.  We will store an entire computation
in~$t$, use~$p,q$ \ts to specify where to inspect it, and use~$h,k$
\ts to certify the result of the inspection.  For an irrational of
higher degree we have a second independent rotation at our disposal.
With three quantifier blocks we can then describe an \emph{unbounded}
computation, making the decision problem undecidable.

\smallskip

\subsection{Notation}\label{ss:notation}
In \defn{Presburger arithmetic} (PA) we quantify over the integers
and use addition and order.  We write formulas in \defn{prenex form},
with a string of quantifiers, the \defn{prefix}, followed by a
quantifier-free formula, the \defn{matrix}.  A formula with no free
variables is a \defn{sentence}.  The matrix is a Boolean combination
of \defn{atoms}, i.e., linear inequalities with integer coefficients
and constant terms.  We allow both \ts $\le$ \ts and \ts $<$,
and use equalities as abbreviations for pairs of weak inequalities.

For a fixed real~$\alpha$, in \defn{$\alpha$-PA} we allow coefficients
and constant terms in \ts $\Z[\alpha]$, \ts the set of values of
integer polynomials at~$\alpha$.  We define \defn{$(\alpha,\beta)$-PA}
similarly, with two fixed scalars.  These scalars do not occur as
variables.  A \defn{quadratic irrational} has degree two over~$\Q$.
In this case the field \ts $\Q(\alpha)$ \ts consists of all
\ts $a+b\alpha$ \ts with rational \ts $a,b$.  Clearing positive
denominators, we take \ts $a,b\in\Z$ \ts written in binary.  In our
undecidability results the degrees of the polynomials specifying the
coefficients are bounded.

A \defn{block} is a maximal string of like quantifiers, so
\ts $\forall^k$ \ts denotes a block of \ts $k$ \ts universal integer
quantifiers, and similarly for \ts $\exists^k$.  We write \ts $\Sigma_j$ \ts and \ts $\Pi_j$ \ts for
formulas with \ts $j$ \ts alternating blocks starting with \ts $\exists$
\ts and \ts $\forall$, \ts respectively.  Unused variables are allowed.
Finite conjunctions and disjunctions within either class stay in that
class, by renaming variables and joining corresponding blocks.
A \defn{guard} restricts the range of a quantifier.  For example,
to restrict~$x$ \ts to \ts $\N=\{0,1,\ldots\}$ \ts we write
\ts $\exists x\,(x\ge0\land F)$ \ts or
\ts $\forall x\,(x\ge0\Rightarrow F)$.

We call sentences \defn{short} when both the number of
variables and the number of inequalities are bounded by fixed constants.
A truth table on these inequalities reduces the number of Boolean
operations to a constant as well.

Write \ts $\lfloor x\rfloor$, \ts $\lceil x\rceil$ \ts and
\ts $\{x\}=x-\lfloor x\rfloor$ \ts for the floor, ceiling and
fractional part of~$x$, respectively.  Let \ts $N$ \ts be the input
bit length, including variable indices.  All logarithms are to base two.  Subscripts on \ts $O$ \ts and
\ts $\gg$ \ts record allowed dependencies of the constants, with
\ts $f\gg g$ \ts meaning \ts $g=O(f)$ \ts for nonnegative functions.
Write
\[
 E_0(n)\ :=\ n\,,\qquad
 E_{j+1}(n)\ :=\ 2^{E_j(n)}\,,\qquad
 j\text{-}\EX\ :=\ \bigcup_{a\ge1}\.\DS\bigl(E_j(N^a)\bigr)\ts.
\]
In particular, \ts $0$-$\EX=\PS$ \ts and \ts $1$-$\EX=\EX$.
The classes \ts $\Sigma_j$ \ts and \ts $\Pi_j$ \ts describe the
syntax of formulas.  The superscript in \ts $\Sigma_j^{\mathsf P}$
\ts and \ts $\Pi_j^{\mathsf P}$ \ts denotes a complexity class, see
Section~\ref{s:CS}.

\smallskip

\subsection{Quadratic irrationals}
Our first result gives two different answers to the question of how
fast the complexity grows with the number of quantifier blocks.

\smallskip

\begin{thm}\label{main}
Fix a real quadratic irrational~$\alpha$ \ts and an integer~$r\ge3$.
For the truth problem for \ts $r$-block $\alpha$-PA sentences we have
the following bounds.
\begin{enumerate}
\item The problem is \ts $(r-1)$-$\EX$-complete \ts and belongs to
\ts $\DS(E_{r-1}(O_\alpha(N)))$.  For some \ts $\delta>0$ \ts it lies
outside \ts $\DS(E_{r-1}(\lfloor\delta N/\log_2(N+2)\rfloor))$.
\item For short sentences we have the bounds
\[
 \DS\bigl(E_{r-2}(O(N))\bigr)\quad\text{and}\quad
 \DT\bigl(E_{r-1}(O(N))\bigr)\ts.
\]
Here the constants may depend on~$\alpha$ \ts and the two fixed bounds.
\item There is a constant~$c_\alpha$ \ts such that the restriction to
at most \ts $c_\alpha r$ \ts variables and at most \ts $c_\alpha r$
\ts inequalities is \ts $(r-2)$-$\EX$-complete.  For some \ts $\delta>0$
\ts this restriction lies outside \ts $\DS(E_{r-2}(\lfloor\delta N\rfloor))$.
\end{enumerate}
\end{thm}

\smallskip

Hieronymi, Nguyen and Pak~\cite[Theorems~1.2 and~1.3]{HNP} obtained
a time upper bound of height~$r$ \ts for general sentences and a space
lower bound of height~$r-3$ \ts for short sentences, the latter for
\ts $r\ge4$.  Theorem~\ref{main} determines the deterministic space
height for each of the two families.  Already for three blocks the two
answers are different, doubly exponential space in~(i) and exponential
space in~(iii).

\smallskip

\begin{thm}\label{hard}
For every fixed quadratic irrational~$\alpha$, the following bounds
hold for short $\alpha$-PA sentences, with a sufficiently large constant
bound on the number of inequalities.
\begin{center}
\begin{tabular}{cccc}
Prefix & Variables & Blocks & Complexity\\[2pt] \hline
\rule{0pt}{14pt}$\exists\ts\forall^2\ts\exists^2$ & 5 & 3 & $\PS$-hard\\
$\exists\ts\forall\ts\exists\ts\forall$ & 4 & 4 & $\PS$-hard\\
$\exists^3\ts\forall^2\ts\exists^3$ & 8 & 3 & $\EX$-complete
\end{tabular}
\end{center}
\end{thm}

\smallskip

\begin{thm}\label{upper}
Fix a quadratic irrational~$\alpha$.  For short $\alpha$-PA sentences
beginning with an existential block, the following problems belong
to~$\ph$.
\begin{enumerate}
\item The truth problem with at most two blocks.
\item The truth problem with at most three blocks and at most four variables.
\end{enumerate}
For sentences beginning with a universal block the corresponding
problems belong to~$\Pi_2^{\mathsf P}$.
\end{thm}

\smallskip

\begin{cor}\label{cor:optimal}
Fix a quadratic irrational~$\alpha$ \ts and consider short
$\alpha$-PA sentences with a fixed prefix.  Unless \ts $\PS=\ph$,
at least three blocks are necessary for $\PS$-hardness.  Under the
same assumption the minimum number of variables is five with three
blocks, and four if more blocks are allowed.  For $\EX$-hardness at
least three blocks are necessary unconditionally.
\end{cor}

\smallskip

\begin{proof}
Apply Theorems~\ref{hard} and~\ref{upper}, using closure of~$\PS$
\ts under complement and the strict inclusion \ts $\PS\subsetneq\EX$.
Indeed, $\PS$-hardness for a problem in either \ts $\ph$ \ts or
\ts $\Pi_2^{\mathsf P}$ \ts would give \ts $\PS=\ph$.
A prefix with at most three variables has at most three blocks.
\end{proof}

\smallskip

\subsection{Other irrationals}
The undecidability result takes a particularly simple form when we
allow two scalars.  We use the same formula for every admissible pair.

\smallskip

\begin{thm}\label{thm:indep}
There is a fixed formula \ts $\varphi(n)$ \ts of $(\alpha,\beta)$-PA
with prefix \ts $\exists^2\ts\forall^{14}\ts\exists^3$ \ts and
coefficients in \ts $\Z+\Z\alpha+\Z\beta$ \ts such that for every real pair
\ts $\alpha,\beta$ \ts with \ts $1,\alpha,\beta$ \ts linearly independent
over~$\Q$, \ts the set
\[
 \bigl\{n\in\N\ :\ \varphi(n)\text{ holds}\bigr\}
\]
is recursively enumerable, complete for that class under computable
many-one reductions and independent of the two scalars.
\end{thm}

\smallskip

\begin{cor}[{\rm Conjecture~8.1 in~\cite{HNP}}]\label{cor:nonquad}
For every nonquadratic irrational~$\alpha$, the truth problem for
$\alpha$-PA sentences with three alternating quantifier blocks is
undecidable.  This holds with prefix
\ts $\exists^2\ts\forall^{14}\ts\exists^3$, \ts a bounded number of
inequalities and coefficients in \ts $\Z+\Z\alpha+\Z\alpha^2$.
\end{cor}

\smallskip

\subsection{Outline of the paper}
We recall the complexity classes and reductions in Section~\ref{s:CS},
review earlier work in Section~\ref{history} and prove
Theorem~\ref{thm:indep} in Section~\ref{sec:nonquad}.  The rest of the
paper concerns a single quadratic irrational.  Sections~\ref{words}--\ref{large}
give the three reductions with few variables.  Section~\ref{period}
extends the last reduction to arbitrary block counts.
The upper bounds use a common lemma on systems of linear inequalities
in the two real embeddings of a quadratic field.  We prove it in
Section~\ref{geom} and apply it to short sentences in
Sections~\ref{two} and~\ref{plane}, and to finite automata in
Section~\ref{auto}.

\medskip

\section{Complexity background}\label{s:CS}

We recall the complexity classes used in this paper and the relations
between them.  For general background see~\cite{AB,Gold}.

\smallskip

\subsection{Decision problems and reductions}
We identify a decision problem with the \defn{language} of binary
strings encoding its positive instances.  A \defn{many-one reduction}
from~$A$ \ts to~$B$ \ts is a function~$f$ \ts such that
\ts $x\in A$ \ts if and only if \ts $f(x)\in B$.  For complexity
bounds we require~$f$ \ts to be computable in polynomial time.
A problem is \defn{hard} for a class if every problem in the class
reduces to it, and \defn{complete} if it also belongs to the class.
For example, a polynomial-time reduction from~$A$ \ts to~$B$ \ts
and a polynomial-space algorithm for~$B$ \ts give a polynomial-space
algorithm for~$A$, \ts since \ts $|f(x)|$ \ts is polynomial in~$|x|$.
Here \ts $|x|$ \ts denotes the length of the string~$x$.

A language is \defn{decidable} if a Turing machine halts on every input
and answers the membership question correctly.  It is \defn{recursively
enumerable} if a machine halts precisely on the members.  For completeness
in this latter class we allow arbitrary total computable many-one
reductions.  The halting problem for a universal Turing machine is the
standard example of a complete, undecidable problem in this class.

\smallskip

\subsection{Time and space}
For input length~$N$, write \ts $\DT(f(N))$ \ts and \ts $\DS(f(N))$
\ts for the classes decidable by deterministic Turing machines in
\ts $O(f(N))$ \ts steps and \ts $O(f(N))$ \ts work tape cells,
respectively.  We write \ts $\mathrm{poly}(N)$ \ts for a polynomial
bound in~$N$.  Thus
\[
 \classP\ :=\ \bigcup_{a\ge1}\.\DT(N^a)\,,\quad
 \PS\ :=\ \bigcup_{a\ge1}\.\DS(N^a)\,,\quad
 \EX\ :=\ \bigcup_{a\ge1}\.\DS(2^{N^a})\ts.
\]
More generally, \ts $j$-$\EX$ \ts uses the tower~$E_j$ \ts of
Section~\ref{ss:notation}.  We say that a bound has \defn{height}~$j$
when it is written as \ts $E_j(p(N))$ \ts with a polynomially bounded
argument~$p(N)$.  For instance, \ts $E_2(N)=2^{2^N}$ \ts has height two.  The space hierarchy theorem~\cite{Gef} gives
\ts $\PS\subsetneq\EX$ \ts and strict inclusion at every successive
height.

\smallskip

\subsection{The polynomial hierarchy}
Set \ts $\Sigma_0^{\mathsf P}=\Pi_0^{\mathsf P}=\classP$.
For \ts $i\ge1$, a language~$A$ \ts is in \ts $\Sigma_i^{\mathsf P}$
\ts if there is a polynomial-time predicate~$R$ \ts such that
\[
 x\in A\quad\Longleftrightarrow\quad
 \exists\ts u_1\ \forall\ts u_2\ \cdots\ Q_i\ts u_i\quad
 R(x,u_1,\ldots,u_i)\ts,
\]
where the quantifiers alternate and the \ts $u_j$ \ts are binary
strings of length bounded by a polynomial in the input length~$|x|$.
Starting with \ts $\forall$ \ts gives \ts $\Pi_i^{\mathsf P}$,
\ts the class of complements of languages in \ts $\Sigma_i^{\mathsf P}$.
In particular,
\ts $\Sigma_1^{\mathsf P}=\NP$ \ts and \ts $\Pi_1^{\mathsf P}=\coNP$.
The \defn{polynomial hierarchy} \ts $\PH$ \ts satisfies
\[
 \classP\ \subseteq\ \NP\ \subseteq\ \ph\
 \subseteq\ \PH\ :=\ \bigcup_{i\ge0}\.\Sigma_i^{\mathsf P}
 \ =\ \bigcup_{i\ge0}\.\Pi_i^{\mathsf P}\ \subseteq\ \PS\ts.
\]
The last inclusion follows by enumerating the strings one block at
a time, reusing space.  The second level consists of the two classes
\ts $\ph$ \ts and \ts $\Pi_2^{\mathsf P}$.

We use the following description of~$\ph$.  A positive instance has
a certificate~$u$ \ts for which there is no counterexample~$v$.
For a negative instance every~$u$ \ts admits such a counterexample.
Both strings have polynomial length, and we can check in polynomial
time whether~$v$ \ts is a counterexample to~$u$.
The integer quantifiers of \ts $\alpha$-PA \ts have no such length
bound.  This is why we need the short descriptions in Section~\ref{geom}.

For comparison, the \ts $i$-th existential level of the \defn{weak
exponential hierarchy} is \ts $\NEXP^{\Sigma_{i-1}^{\mathsf P}}$
\ts for \ts $i\ge1$, see~\cite{Haa14}.  Here \ts $\NEXP$ \ts denotes
nondeterministic time \ts $2^{\mathrm{poly}(N)}$, \ts and the superscript
allows queries to a language in the indicated class, with each answer
supplied in one step.  A nondeterministic machine accepts if at
least one sequence of choices leads to acceptance.


\medskip

\section{Historical background}\label{history}

\subsection{Presburger arithmetic}
Presburger~\cite{Pre} proved decidability of the first-order theory of
addition in 1929.  In \defn{quantifier elimination} one replaces a
quantified formula by an equivalent quantifier-free formula, allowing
congruences.  For example, for fixed \ts $m>0$, \ts eliminating~$y$ \ts from
\ts $\exists y\,(x=a+my)$ \ts gives \ts $x\equiv a\pmod m$.  Cooper's
algorithm~\cite{Coo} made this approach particularly useful for
computation.  The subsequent complexity bounds were much larger than
one might expect from the elementary nature of the atomic formulas.
Fischer and Rabin~\cite{FR} proved a doubly exponential lower bound
even for nondeterministic time.  Oppen~\cite{Opp} gave a triply
exponential deterministic time upper bound.  Berman~\cite{Ber} gave
a characterization in terms of alternating computation, in which
existential and universal choices are both allowed.

The number of quantifier blocks was studied by Reddy and
Loveland~\cite{RL}, F\"urer~\cite{Fur} and Scarpellini~\cite{Sca},
among others.  Haase~\cite{Haa14} proved that with \ts $i+1$ \ts
blocks beginning with an existential block, for fixed \ts $i\ge1$,
the problem is complete for the \ts $i$-th level of the weak
exponential hierarchy.  In particular a fixed number of blocks
suffices for very high complexity even in ordinary Presburger arithmetic.
See~\cite{Haa18} for a survey, and~\cite{HKMMZ} for a singly exponential
procedure eliminating one existential block.

\smallskip

\subsection{Few variables}
A second restriction comes from integer programming.  Lenstra~\cite{Len}
proved that in fixed dimension one can decide in polynomial time
whether a system of rational linear inequalities has an integer
solution.  Kannan~\cite{Kan} treated the parametric problem.  For every
integer vector~$x$ \ts satisfying \ts $Ax\le b$, \ts one asks whether
there is an integer vector~$y$ \ts satisfying \ts $By\le Cx+d$.  Woods~\cite{Woo} proved polynomial-time decidability for short
sentences with two blocks and arbitrary Boolean operations, see also
\cite[Theorem~1.9]{NP}.  The restriction on the number of inequalities
matters here.  With unrestricted Boolean formulas Gr\"adel~\cite{Gra}
proved NP-completeness for the prefix \ts $\exists\forall^2$,
and Sch\"oning~\cite{Sch} reduced this to one existential and one
universal variable.

Nguyen and Pak~\cite{NP} proved that short sentences with \ts $i+2$
\ts blocks, starting existentially, give complete problems for
\ts $\Sigma_i^{\mathsf P}$, \ts for every fixed \ts $i\ge1$.
For \ts $i=1$ \ts they obtained NP-completeness with ten inequalities
and the five variables in~\eqref{eq:five}.  Their use of continued
fractions is worth comparing with the construction below.  In the
rational problem the coefficients specify a finite continued fraction
encoding the instance.  In the quadratic problem a single fixed unit
supplies positions for words of arbitrary length.

For algebraic coefficients the feasibility of a system of weak
linear inequalities in fixed dimension still admits a polynomial-time
algorithm, by the work of Khachiyan
and Porkolab~\cite{KP}, see~\cite[Theorem~1.1]{HNP}.  The difficulty
with a second block is already visible in the example
\[
 \exists\ts t\in\Z\ \ \forall\ts p,q\in\Z \qquad
 \Phi(t,p,q)\ts.
\]
Even if each fiber can be tested efficiently for a given~$t$, we
need control of the size of a description of a suitable~$t$.
The proof in Section~\ref{two} uses a bounded sum of powers of a unit.
The exponents are written in binary.

\smallskip

\subsection{Real and integer quantifiers}
An important precursor is the study of expansions of the ordered
additive group of the reals.  Consider
\[
 (\R,<,+,\Z,\alpha\Z)\qquad\text{and}\qquad
 (\R,<,+,\Z,x\mapsto\alpha x)\ts.
\]
In the first structure two discrete subgroups are named.  In the
second we can apply the scalar to every real variable.  Here the
variables range over~$\R$, and membership in~$\Z$ \ts is a predicate.
Hieronymi~\cite{Hie16} proved decidability of the first theory for
quadratic~$\alpha$, and also treated the scalar map for the golden
ratio.  He subsequently established decidability of the second
theory for every quadratic irrational~\cite{Hie19}.  In the opposite
direction the work of Hieronymi and Tychonievich~\cite{HTy} implies
undecidability of the second theory for nonquadratic irrationals.

A decision algorithm for the second theory also decides its fragment
with all quantifiers restricted to integers.  To go in the other
direction for an undecidability proof one must check which variables
are needed and how they are quantified.  Hieronymi, Nguyen and
Pak~\cite[Theorems~1.5 and~7.1]{HNP} accomplished this by coding finite
sets of pairs.  They obtained four blocks, each of length at most
\ts $20\,000$.  Their Conjecture~8.1 asks for three.  In Section~\ref{sec:nonquad}
we read a finite sequence using a function defined at every position
of the code.  Consequently a universal check of the transitions
requires no separate witnesses for missing entries.

\smallskip

\subsection{Numeration and automata}
Ostrowski~\cite{Ost} used the denominators of continued fraction
convergents as place values in an expansion of integers.  The
\defn{convergents} are the rational numbers obtained by truncating
the continued fraction.  For a
quadratic irrational the continued fraction is eventually periodic.
Hieronymi and Terry~\cite{HTe} showed that in this case addition of
Ostrowski expansions can be recognized by a finite automaton,
as defined in Section~\ref{auto}.
There are now several variations on this theme.  Hieronymi et
al.~\cite{HMOSSS} established a uniform decidability theorem for
expansions by a \defn{Sturmian word}, an infinite binary word having
exactly \ts $n+1$ \ts distinct factors of length~$n$ \ts for each
\ts $n\ge1$.  Schaeffer, Shallit and Zorcic~\cite{SSZ} constructed
automata for the graphs of \defn{inhomogeneous Beatty sequences}
\ts $n\mapsto\lfloor n\alpha+\beta\rfloor$ \ts with parameters in
a common quadratic field.

The connection between arithmetic and automata goes back to
B\"uchi~\cite{Buc}.  Of particular relevance here are the
nonelementary lower bounds for the weak monadic second order theory
of one successor, due to Meyer and Stockmeyer~\cite{Mey,Sto}, see
also~\cite{Rei}.  In this theory one quantifies over natural numbers
and finite sets of natural numbers, with the successor map
\ts $n\mapsto n+1$.  The lower bounds exceed towers of every fixed
height.  One can use a set of positions to store a binary
counter.  Knowing how to compare positions at distance~$h$ \ts then
enables one to compare positions at distance \ts $h2^h$.
The cost of that operation in quantifiers, and the distance available
at the start, determine the lower bound.

Hieronymi, Nguyen and Pak~\cite[$\S\S$4--6]{HNP} used Ostrowski
representations both to build decision automata and to encode long
computations.  In particular, their Theorem~1.4 gives PSPACE-hardness
with prefix \ts $\exists^6\forall^4\exists^{11}$.  For
\ts $\alpha=\sqrt2$ \ts they give the explicit bound \ts $10^6$ \ts on
the number of inequalities.  Here we minimize the number of variables
without trying to optimize this latter constant.  We replace the
convergents by powers of a large quadratic unit.  Congruences between
these powers give the first comparison distance, exponential with a
single modulus and doubly exponential with a variable modulus.
The latter estimate uses a result of Kurlberg and Rudnick~\cite{KR}
on the multiplicative order modulo primes of a fixed integer matrix
with eigenvalues \ts $\lambda,1/\lambda$, \ts where \ts $\lambda>1$.
For the upper bound we use both real embeddings of the quadratic
field to control the number of automaton states after eliminating
a block of variables.

\medskip

\section{Two independent irrational scalars}\label{sec:nonquad}

Throughout this section, \ts $1,\alpha,\beta$ \ts are linearly independent
over~$\Q$.  We prove Theorem~\ref{thm:indep} by coding the successive
configurations of a machine.  The main point is that \emph{every} pair
of nonnegative integers will specify a unique finite word.  We can then
test a computation by excluding a bad pair of consecutive configurations.
If a position could have no value, such a test might miss an illegal step.

The idea of using a closest point in a finite rectangle goes back to
Hieronymi, Nguyen and Pak~\cite[$\S$7.2]{HNP}.  They use two Ostrowski
expansions to control the sides of the rectangle and code membership
in a finite set of pairs.  Here we use squares, work on the circle,
and encode a word in its given order.  Two elementary minimizations
suffice, one to choose the positions and the other to read the letters.

\smallskip

\subsection{Positions}\label{ss:nq-pos}
On the circle \ts $\R/\Z$ \ts the distance from~$x$ \ts to~$y$ \ts is
\ts $\|x-y\|$, \ts where \ts $\|t\|:=\min_{k\in\Z}|t-k|$.
We use the elementary fact that for irrational~$\theta$ \ts the
rotation \ts $x\mapsto x+\theta\bmod 1$ \ts has dense forward orbits.
Indeed, by the pigeonhole principle we can choose \ts $q>0$ \ts with
\ts $\delta=\|q\theta\|$ \ts arbitrarily small.  The first
\ts $\lfloor1/\delta\rfloor+1$ \ts points obtained by stepping
by~$q\theta$ \ts leave gaps of length at most~$\delta$.

For \ts $A,d\in\N$, let \ts $P_d(A)$ \ts be the least minimizer
of
\[
  \|\alpha(A-i)\| \qquad \text{over} \quad 0\le i\le d\,,\quad i\in\Z\..
\]
Put \ts $M(A):=\{d\in\N:P_d(A)=d\}$.  This set starts at~$0$ and ends
at~$A$, since the minimum is zero precisely when \ts $d\ge A$.
Write \ts $\Next(A,d,e)$ \ts if \ts $d,e$ \ts are successive
elements of~$M(A)$ \ts in increasing order.  We have
\begin{equation}\label{eq:nq-next}
 \Next(A,d,e) \quad\Longleftrightarrow\quad
 d<e\,,\quad P_{e-1}(A)=d\,,\quad P_e(A)=e\..
\end{equation}
Indeed, as the upper bound increases by one, the minimizer either stays
put or changes to the new index.  Thus \ts $P_j(A)$ \ts is the largest
element of~$M(A)$ at most~$j$.

For example, let \ts $\alpha=\sqrt2$ \ts and \ts $A=5$.
The six distances, in order and rounded to three decimal places, are
\[
 0.071\,,\quad 0.343\,,\quad 0.243\,,\quad 0.172\,,\quad
 0.414\,,\quad 0\ts.
\]
Only the last improves on the first, so \ts $M(5)=\{0,5\}$.
The next lemma shows how to add exactly one new position while
retaining all the preceding ones.

\smallskip

\begin{lemma}\label{lem:nq-extend}
For every \ts $A\in\N$ \ts there are arbitrarily large integers \ts $B>A$
\ts such that \ts $M(B)=M(A)\cup\{B\}$.
\end{lemma}

\smallskip

\begin{proof}
Take a positive integer~$r$ \ts such that
\[
  \|\alpha r\| \ < \ \|\alpha j\| \qquad (1\le j<r)\,.
\]
There are arbitrarily large such~$r$, with \ts $\|\alpha r\|\to0$,
by density of the irrational rotation.  Put \ts $B=A+r$.
The distances \ts $\|\alpha(A-i)\|$, \ts $0\le i\le A$, \ts are distinct.
Indeed, two equal distances would give \ts $A-i=\pm(A-j)$ \ts by
irrationality, and both sides before choosing the sign are nonnegative.
Replacing~$A$ by~$B$ changes each distance by at most~$\|\alpha r\|$.
For all sufficiently late choices of~$r$ their order is preserved, so
\ts $P_d(B)=P_d(A)$ \ts for all \ts $d\le A$.

For \ts $A<i<B$, we have \ts $1\le B-i<r$, \ts whence
\[
 \|\alpha(B-i)\| \ > \ \|\alpha r\| \ = \ \|\alpha(B-A)\|\..
\]
Thus the minimizer stays at~$A$ until it changes to~$B$, as desired.
\end{proof}

\smallskip

\subsection{Letters}\label{ss:nq-letters}
For \ts $e,T\in\N$, denote by \ts $F_e(T)$ \ts the first coordinate of
the lexicographically least pair \ts $(s,t)$ \ts minimizing
\begin{equation}\label{eq:nq-min}
  \|\alpha T-\alpha s+\beta t\|
  \qquad\text{over}\quad (s,t)\in\{0,\ldots,e\}^2\..
\end{equation}
Given \ts $A,T\in\N$, write \ts $M(A)=\{0=d_0<d_1<\ldots<d_m=A\}$.
Associate to this pair of integers the word
\begin{equation}\label{eq:nq-word}
   F_{d_1}(T)\,,\ F_{d_2}(T)\,,\ \ldots\,,\ F_{d_m}(T)\..
\end{equation}
Thus the letter on the interval from~$d$ to~$e$ is specified by
\[
 \Read(A,T,d,e,c) \quad\Longleftrightarrow\quad
 \Next(A,d,e) \ \land\ F_e(T)=c\..
\]

\smallskip

\begin{lemma}\label{lem:nq-word}
Every finite word over~$\N$ has a representation~\eqref{eq:nq-word}.
The relation \ts $\Read$ \ts is $\Sigma_2$-definable using only integer
linear combinations of \ts $1,\alpha,\beta$ \ts as coefficients.
\end{lemma}

\smallskip

\begin{proof}
Let \ts $c_1,\ldots,c_m$ \ts be the desired word.  We construct \ts
$d_0=0<d_1<\ldots<d_m$ \ts as in Lemma~\ref{lem:nq-extend}, maintaining
a nonempty open set~$U$ on the circle \ts $\R/\Z$, initially the entire
circle.  At each step all points \ts $\alpha T\bmod 1$ \ts in~$U$ give
the letters already specified.

At step~$i$, choose \ts $t\in\N$ \ts such that
\[
  x \ := \ \alpha c_i-\beta t \pmod{1} \quad\text{lies in}\quad U\..
\]
This is possible by irrationality of~$\beta$.  Apply
Lemma~\ref{lem:nq-extend} with \ts $A=d_{i-1}$ \ts to choose
\ts $d_i>\max\{c_i,t\}$ \ts with \ts $M(d_i)=M(d_{i-1})\cup\{d_i\}$.
The points
\[
  \alpha s-\beta v \pmod{1}\,,\qquad 0\le s,v\le d_i\,,\quad s,v\in\Z\,,
\]
are pairwise distinct by linear independence.  At~$x$ the unique closest
point in this finite set is~$x$ itself, with indices~$(c_i,t)$.
Shrink~$U$ to an open arc about~$x$ inside the old~$U$ on which the
same point remains uniquely closest.  This completes the induction.
Take \ts $A=d_m$ \ts and choose \ts $T\in\N$ \ts with
\ts $\alpha T\bmod 1\in U$, \ts by irrationality of~$\alpha$.
This gives~\eqref{eq:nq-word}, including the empty word for~$A=0$.

\smallskip

For definability, in either minimization write \ts $\|L\|=|L-k|$
\ts with the linear guard \ts $-\tfrac12\le L-k<\tfrac12$.
Guess the proposed indices and their integer~$k$.  Universally quantify
the competing indices and their rounding integer.  For each competitor
in range satisfying the guard, require a smaller distance for the
proposed choice, or equality with the proposed indices lexicographically
no larger.  Absolute values are eliminated by splitting into signs.
This gives $\Sigma_2$ definitions of both graphs, including the case
of ties in~\eqref{eq:nq-min}.  Now use~\eqref{eq:nq-next} and closure
under conjunction and existential quantification.
\end{proof}

\smallskip

\subsection{Proof of Theorem~\ref{thm:indep}}\label{ss:nq-proof}
Fix a deterministic universal Turing machine with a two-way infinite
tape and only left and right moves, cf.\
\cite[$\S$6]{Tur}.  Number the tape symbols \ts $0,\ldots,b-1$,
with blank~$0$.  Use a triple \ts $(q,L,R)\in\N^3$ \ts for a
configuration.  Here~$q$ records the state and the scanned symbol.
The digits of~$L$ and~$R$ in base~$b$ record the two sides of the tape,
with the nearest symbols least significant.  Denote the next
configuration by \ts $(q',L',R')$.  A right move writing~$c$ \ts and
reading~$d$ \ts gives
\[
     L' \ = \ bL+c\,, \qquad R \ = \ bR'+d\..
\]
Interchange left and right for a left move.  Taking the finite disjunction
over the table and the new symbol gives a quantifier-free Presburger
relation \ts $\Step(\boldsymbol u,\boldsymbol v)$ \ts on triples.
The halting test is also quantifier-free.

Start on a blank, with a finite input word to the right and a blank
left tape.  Thus the initial triple is \ts $(q_0,0,n)$, \ts where~$n$
is the input in base~$b$, with its first symbol least significant.
Using nonblank input symbols, this is an effective encoding.  We can
choose the machine so that the set of~$n$ for which it halts is
recursively enumerable complete under computable many-one reductions.

\smallskip

Number the possible pairs of state and scanned symbol by
\ts $0,\ldots,m-1$.  Encode a configuration \ts $(q,L,R)$ \ts by
the two letters
\begin{equation}\label{eq:nq-pair}
   2(mL+q)\,,\qquad 2(mR+q)+1\ts.
\end{equation}
Thus a letter specifies a side, a value on that side and the
state and scanned symbol.  Every nonnegative integer has a unique
interpretation as such a letter.

Why repeat~$q$?  Once \ts $q,q'$ \ts are fixed, the transition
condition separates into two independent tests
\[
 \Step\bigl((q,L,R),(q',L',R')\bigr)
 \quad\Longleftrightarrow\quad
 U_{q,q'}(L,L')\ \land\ V_{q,q'}(R,R')\ts.
\]
Indeed, \ts $q$ \ts determines the instruction and \ts $q'$ \ts
specifies the newly scanned symbol~$d$.  For a right move the two
tests are exactly the two equalities above, and similarly for a left
move.  For an impossible state change take both tests to be false.
We can therefore check a move by comparing letters two positions apart.

\smallskip

For \ts $A>0$ \ts the word~\eqref{eq:nq-word} is nonempty.
Let \ts $\Bad(A,T,n)$ \ts assert that at least one of the following
occurs.
\begin{enumerate}
\item The first letter is odd, the last letter is even, or two
successive letters have the same parity.
\item An even letter and the immediately following odd letter specify different
values of~$q$.
\item The first even--odd pair, starting at~$0$, specifies a
configuration other than \ts $(q_0,0,n)$, or the last such pair,
ending at~$A$, specifies a nonhalting configuration.
\item The first and third letters of a run of three consecutive
letters are both even and fail the test~$U_{q,q'}$, or both odd
and fail the test~$V_{q,q'}$.
\end{enumerate}
In~(iii), starting and ending refer to the endpoints of the intervals
carrying the letters.  Consider
\begin{equation}\label{eq:nq-halt}
 \varphi(n)\quad:=\quad
 \exists\,A,T\in\Z\qquad
 \bigl[\,A>0\ \land\ T\ge0\ \land\ \neg\Bad(A,T,n)\,\bigr]\ts.
\end{equation}
If the machine halts, apply Lemma~\ref{lem:nq-word} to the word
encoding its entire computation.  Conversely, in the absence of~(i)
and~(ii) the word splits uniquely into one or more configurations.
The absence of~(iii) gives the required endpoints.  Every pair of
successive configurations gives two overlapping runs of three letters.
The absence of~(iv) says exactly that both transition tests hold.
This proves the equivalence, including the case of one configuration.

\smallskip

\noindent
\emph{Counting the variables.} \ts
Split the violations into finitely many cases by fixing the parities
and the values of \ts $q,q'$ \ts of the letters to be inspected.
We give the count for~(iv).  Choose four consecutive elements
\ts $e_0<e_1<e_2<e_3$ \ts of \ts $M(A)$, using~\eqref{eq:nq-next}
three times.  Only the letters on the first and third intervals have
to be read.  The existential integers needed are as follows.
\begin{center}
\begin{tabular}{rl}
4 & endpoints \ts $e_0,e_1,e_2,e_3$,\\
4 & rounding integers for \ts $\alpha(A-e_i)$, \ts one per endpoint,\\
2 & values on the chosen side, either \ts $L,L'$ \ts or \ts $R,R'$,\\
4 & second indices and rounding integers in the two tests~\eqref{eq:nq-min}.
\end{tabular}
\end{center}
The rounding integer at an interior endpoint serves on both incident
intervals.  The letters themselves are given by~\eqref{eq:nq-pair}.
All comparisons with competitors share three universal integers,
two indices and a rounding integer, since universal quantification
distributes over conjunction.  Each of~(i)--(iii) uses at most three
endpoints and two letter tests, so the same bounds suffice.

One must choose the case \emph{before} the universal comparisons.
Number the cases by \ts $j=0,1,\ldots$ \ts and replace the first
endpoint~$e_0$ \ts in case~$j$ \ts by \ts $x-j(A+1)$, imposing
\[
 j(A+1)\ \le\ x\ <\ (j+1)(A+1)\ts.
\]
These ranges are disjoint and every endpoint belongs to \ts $[0,A]$.
Since \ts $x$ \ts replaces \ts $e_0$, \ts the disjunction still
uses only \ts $14$ \ts existential integers
followed by three universal integers.  Negating in~\eqref{eq:nq-halt}
gives the prefix \ts $\exists^2\ts\forall^{14}\ts\exists^3$.
Only~$n$ \ts varies.  This proves Theorem~\ref{thm:indep}.\qed

\smallskip

\begin{rem}
The same reduction applies directly to the two-counter machines in
\cite[Definition~2 and Theorem~6]{Dud}.  Take \ts $q$ \ts to be the
program index and \ts $L,R$ \ts the two counters.  Increment, conditional
decrement and the jump test are all quantifier-free linear conditions.
For fixed program indices each instruction tests and changes at most
one counter, leaving the other unchanged.  Thus the same separation
applies.
The fixed universal machine above also keeps the number of inequalities
independent of the input.
\end{rem}

\smallskip

\begin{proof}[Proof of Corollary~\ref{cor:nonquad}]
If \ts $\alpha$ \ts is transcendental or algebraic of degree at least
three, then \ts $1,\alpha,\alpha^2$ \ts are linearly independent over~$\Q$.
The construction applies with \ts $\beta=\alpha^2$, \ts since it uses
only irrationality and independence, irrespective of signs.
All coefficients now lie in \ts $\Z+\Z\alpha+\Z\alpha^2$.
In particular, the construction is effective without computing any
digit of~$\alpha$.
\end{proof}

\medskip

\section{Coding a computation by one integer}\label{words}

For the quadratic lower bounds we use the computation transcript
of~\cite[$\S$5]{HNP}.  We need to know the symbols at several specified
positions in a long word.  Two observations simplify the construction.
First, a sufficiently large quadratic unit gives us a convenient set of
positions.  Second, to exclude a forbidden pattern it suffices to exhibit
a discrepancy at \emph{one} of its positions.

\smallskip

\subsection{Positions}
For the rest of the paper fix a quadratic irrational~$\alpha$.
Write \ts $K=\Q(\alpha)=\Q(\sqrt D)$ \ts for the corresponding
quadratic field, where \ts $D>1$ \ts is a squarefree integer.
Its two real embeddings send \ts $z=a+b\sqrt D$, \ts $a,b\in\Q$,
to \ts $z$ \ts and its \defn{conjugate} \ts $z'=a-b\sqrt D$.
The \defn{trace} and \defn{norm} are \ts $\Tr(z)=z+z'$ \ts and
\ts $\mathrm{N}_{K/\Q}(z)=zz'$, \ts respectively.  Both are integers
for \ts $z\in\Z[\sqrt D]$.

An \defn{order} in~$K$ \ts is a subring containing~$1$ \ts whose
additive group is free of rank two.  A \defn{unit} has its inverse in
the same ring.  For a fixed alphabet \ts $\{0,1,\ldots,A\}$,
choose a positive solution \ts $a,b\in\Z$ \ts of Pell's equation
\ts $a^2-Db^2=1$ \ts so large that \ts $\rho=a+b\sqrt D>1000(A+1)$.
Such solutions exist by Pell's theorem, and \ts $\rho'=\rho^{-1}$.
Put
\[
 \OO\ :=\ \Z[\rho]\,,\qquad
 \Delta\ :=\ \rho-\rho'\,,\qquad
 u_i\ :=\ \rho^{J+i}\quad (i\in\Z)\ts,
\]
where \ts $J\ge3$ \ts is a sufficiently large constant to be chosen below.
Since \ts $\rho^2=\Tr(\rho)\rho-1$, \ts we have
\ts $\OO=\Z+\Z\rho$ \ts and \ts $\rho^{-1}=\Tr(\rho)-\rho\in\OO$.
Thus \ts $\rho$ \ts is a unit in the order~$\OO$.
An element \ts $z=p+q\rho\in\OO$ \ts stands for two integer variables.
Both \ts $z$ \ts and \ts $z'$ \ts are linear forms in these variables.

\smallskip

\begin{lemma}\label{powers}
Let \ts $z\in\OO$, \ts $z\ge1$ \ts and \ts $z'>0$.
Then \ts $z$ \ts is a power of~$\rho$ \ts if and only if there is no
\ts $v\in\OO$ \ts satisfying
\begin{equation}\label{small}
 0 \. < \. v \. < \. z \qquad\text{and}\qquad
 0 \. < \. v' \. < \. z'\ts.
\end{equation}
\end{lemma}

\smallskip

\begin{proof}
For a power of~$\rho$, \eqref{small} would put the integer \ts $vv'$ \ts
strictly between zero and one.  Conversely, the condition is invariant
under multiplication by a power of~$\rho$.  Normalize \ts $1\le z<\rho$.
If \ts $z>1$ \ts and \ts $z'>1$, take \ts $v=1$.  If \ts $z>1$ \ts
and \ts $0<z'\le1$, then \ts $q=(z-z')/\Delta$ \ts is a positive integer
less than two.  Thus \ts $z=p+\rho<\rho$, so \ts $p\le-1$ \ts and
\ts $z'<0$, a contradiction.  This leaves \ts $z=1$.
\end{proof}

\smallskip

Represent position \ts $i\ge0$ \ts by~$u_i$.  By Lemma~\ref{powers},
validity is expressed by \ts $z\ge u_0$, \ts $z'>0$ \ts and the
universal condition excluding~\eqref{small}.
Order is the usual order on the first embedding.
The shift \ts $i\mapsto i+k$ \ts is multiplication by~$\rho^k$.
For a specified~$k$ \ts this is a linear map whose integer coefficients
have \ts $O_\rho(|k|+1)$ \ts bits, by the quadratic recurrence.
Only the representatives of positions occur in the formulas, never their
indices.

\smallskip

\subsection{Digits}
For an integer~$T$, a power \ts $u=u_i$ \ts and a specified digit~$a$,
consider the test
\begin{equation}\label{read}
 |T-au-W|\ \le\ u/4\,, \qquad |W'|\ \le\ u'/4\,,\qquad W\in\OO\ts.
\end{equation}
A choice of digit always means a disjunction over the fixed alphabet.

\smallskip

\begin{lemma}\label{digits}
At each position there is at most one pair \ts $(a,W)$ \ts satisfying
\eqref{read}.  If such a pair \ts $(a_i,W_i)$ \ts exists at every
position, then \ts $a_i=0$ \ts for all sufficiently large~$i$, and
\begin{equation}\label{eq:tails}
 W_i\ =\ \sum_{j>i}\.a_j u_j\ts.
\end{equation}
Conversely, every eventually zero word \ts $(a_i)_{i\ge0}$ \ts has a code
\begin{equation}\label{eq:tracecode}
 T\ :=\ \sum_{i\ge0}\.a_i\ts\Tr(u_i)\ts,
\end{equation}
for which \eqref{read} holds even with \ts $1/100$ \ts in place of
\ts $1/4$.
\end{lemma}

\smallskip

\begin{proof}
We use twice the observation that \ts $d\in\OO$, \ts $|d-d'|<\Delta$
\ts and \ts $|d'|<1$ \ts imply \ts $d=0$.  Indeed,
\ts $d-d'\in\Delta\Z$, so \ts $d=d'\in\Z$.
For two witnesses \ts $W,V$ \ts at~$u$, take \ts $d=(W-V)/u$.
Then \ts $|d|\le A+1/2$ \ts and \ts $|d'|\le1/2$.
This gives \ts $W=V$, after which the digit is unique.

For two successive positions take
\ts $d=(W_i-W_{i+1}-a_{i+1}u_{i+1})/u_i$.  By~\eqref{read},
\[
 |d|\ \le\ A+\tfrac14+\tfrac14\ts\rho\,,\qquad
 |d'|\ \le\ \tfrac14+(A+\tfrac14)/\rho\ts.
\]
Again \ts $d=0$.  For all large~$i$ \ts the pair \ts $(0,0)$ \ts works,
so telescoping gives~\eqref{eq:tails}.
Finally, for~\eqref{eq:tracecode} use~\eqref{eq:tails} and sum geometric
series.  The lower powers contribute at most \ts $Au_i/(\rho-1)$,
the conjugate terms in~$T$ \ts at most \ts $A/(\rho-1)$, and
\ts $|W_i'|\le Au_i'/(\rho-1)$.
\end{proof}

\smallskip

We call an integer~$T$ \ts a \defn{valid code} if every position has
a digit in the prescribed alphabet.  In this case we call~$W_i$ \ts
the \defn{tail} at~$i$, by~\eqref{eq:tails}.  We require validity in
every reduction.  To prescribe an
\defn{initial word} \ts $a_0,\ldots,a_m$, put
\ts $P=\sum_{i=0}^m a_i u_i$ \ts and require
\begin{equation}\label{input}
 |T-P-W|\ \le\ 1/4\,,\qquad |W'|\ \le\ u_m'/4\,,\qquad W\in\OO\ts.
\end{equation}
Indeed, at \ts $i\le m$ \ts use \ts $W+\sum_{i<j\le m}a_j u_j$
\ts in~\eqref{read}.  The same geometric series bounds prove the
claim and show that~\eqref{eq:tracecode} satisfies~\eqref{input}
with \ts $1/100$ \ts in place of \ts $1/4$.
Only a constant number of coefficients of \ts $O_\rho(m+1)$ \ts bits
are needed to prescribe the entire word.

\smallskip

\subsection{Local rules}\label{ss:machine}
Fix a deterministic universal one-tape machine with a left end.
Its initial tape contains the program of a decider and the input.
A fixed decider using space~$s$ \ts on an input of length~$\ell$
\ts can be simulated in \ts $O(s+\ell)$ \ts cells.  The interpreter
scans the fixed program between moves and stores the simulated
tapes side by side, marking the head positions.
This allows us to use the same alphabet and local rules at all
tower heights.  Enlarge~$A$ \ts at the outset to accommodate all the
fixed alphabets below.

Choose a row width \ts $w\ge4$ \ts large enough for the simulation,
including a wall at each end.  Each wall and each tape letter,
possibly carrying a head and a state, has its own positive digit.
In particular the ordinary blank is positive.  Reserve zero for
erasure.  Each row represents one configuration.  Concatenating the
rows in time order gives the \defn{computation transcript}.  For a
fixed finite function~$f$, require
\begin{equation}\label{update}
 a_{i+w}\ =\ f(a_{i-1},a_i,a_{i+1})\qquad(i\ge0)\ts.
\end{equation}
At \ts $i=0$ \ts use a dummy left neighbor.  A wall reads only its
inward neighbor, so no update uses information across a row boundary.

Before acceptance use the usual one-step update, keeping a rejecting
configuration unchanged.  An accepting head becomes zero.  A zero
remains zero, and a cell with an erased neighbor in its row becomes
zero, including a wall with an erased inward neighbor.  Other walls
stay fixed.  On inputs to~$f$ \ts left unspecified take any positive
output.  Starting with the prescribed initial row, each row before
acceptance is the unique genuine configuration.  After acceptance
erasure spreads across the entire row.  Thus an eventually zero word
satisfying~\eqref{update} exists \emph{if and only if} the decider accepts.

\medskip

\section{Polynomial space with four or five variables}\label{pspace}

Take the program in~$\S$\ref{ss:machine} to decide a fixed
\ts $\PS$-complete language and let~$w$ \ts be a polynomial space
bound including the simulation overhead.  We can compute
\ts $\rho^w$ \ts and the coefficients in~\eqref{input} for the whole
initial row in polynomial time.

\smallskip

\subsection{Five variables}
Guess \ts $T\ge0$.  Require~\eqref{input} and the existence of a digit
at every position.  For each quadruple \ts $(a,b,c,d)$ \ts with
\ts $f(a,b,c)\ne d$, require
\[
 (a_{i-1}\ne a)\ \vee\ (a_i\ne b)\ \vee\
 (a_{i+1}\ne c)\ \vee\ (a_{i+w}\ne d)\ts.
\]
Handle \ts $i=0$ \ts separately using the dummy neighbor.
By Lemma~\ref{digits}, these tests are equivalent to~\eqref{update}.
For instance, to certify \ts $a_i\ne b$ \ts take the disjunction
of~\eqref{read} over the digits other than~$b$.  We can reuse the
same witness for every alternative, including the four choices of
position.
Thus the whole disjunction uses only two existential integers.

To check a rule at \ts $z=u_i$, read at the powers
\ts $\rho^{-1}z,z,\rho z,\rho^w z$.  For an invalid~$z$ \ts
allow instead a witness~\eqref{small}.  We still have to check all
the rules without allocating a new pair of witnesses to each rule.
Number the tests by distinct nonnegative integers~$j$.  For a
universally quantified element \ts $Z=p+q\rho$, use test~$j$ \ts
at \ts $z=Z-j$ \ts in the range
\[
 z\ \ge\ u_0\,,\qquad 0 \. < \. z'\ \le\ u_0'\ts.
\]
These ranges are disjoint in~$Z'$ \ts and each contains every genuine
position after translation.  Use \ts $Z=0$ \ts for~\eqref{input}
and impose no conditions elsewhere.  This gives the prefix
\ts $\exists T\ts\forall p,q\ts\exists h,k$, where \ts $h+k\rho$
\ts is either the digit witness or the witness in~\eqref{small} or
\eqref{input}.

\smallskip

\subsection{Four variables}\label{four}
We can save a further variable at the expense of another quantifier
block.  We keep only the coefficient of~$\rho$ \ts in each of the
two pairs above.  One final universal integer will test membership
in intervals modulo one.

For a positive integer~$q$, put
\[
 \delta\ :=\ \fracp{q\rho'}\,,\qquad
 z\ :=\ \Delta q+\delta\in\OO\,,\qquad
 q_i\ :=\ (u_i-u_i')/\Delta\in\Z\ts,
\]
so \ts $z=q\rho-\lfloor q\rho'\rfloor$ \ts and \ts $z'=\delta$.
Under the guard \ts $0<\delta\le u_{-1}'$ \ts the powers correspond exactly to
\ts $q=q_i$ \ts with \ts $i\ge-1$.  In this range a nonpower is
certified by a single integer~$b$ \ts satisfying
\begin{equation}\label{skip}
 0<b<q\,,\qquad 0<\fracp{b\rho'}<1/4\,,\qquad
 0<\fracp{(q-b)\rho'}<1/4\ts.
\end{equation}
Indeed the two fractions then sum to~$\delta$, and
\ts $v=\Delta b+\fracp{b\rho'}$ \ts satisfies~\eqref{small}.
Conversely, if~\eqref{small} holds, both \ts $v$ \ts and \ts $z-v$
\ts are positive with conjugates in \ts $(0,1/4)$.  Their coefficients
of~$\rho$ \ts are positive integers.  Indeed, a negative coefficient
would make the value negative, and a zero coefficient would make
the conjugate an integer.  Thus \ts $b=(v-v')/\Delta$ \ts
satisfies~\eqref{skip}.

\smallskip

Use \ts $q=q_{i-1}$ \ts for the rule centered at~$i$.  All reads now
have offsets \ts $k\in\{0,1,2,w+1\}$ \ts from~$z$.  Require the
existence of a digit at offset one by a separate test.  Recognize the
first cell by \ts $q=q_{-1}$.  For \ts $b\in\Z$, let~$\omega$ \ts
represent \ts $b\rho'$ \ts modulo one in \ts $[-1/2,1/2)$.
Set \ts $d=\lceil8\rho^k\rceil$.  In place of~\eqref{read} use
\begin{equation}\label{onevar}
 |T-a\rho^k\Delta q-\Delta b|\ <\ \rho^k\Delta q/8\,,
 \qquad |\omega|\ <\ \delta/d\ts.
\end{equation}
At a genuine power~$z$ \ts these imply~\eqref{read} with
\ts $u=\rho^k z$ \ts and \ts $W=\Delta b+\omega\in\OO$.
Indeed, \ts $W'=\omega$ \ts and
\[
 A\rho^k\delta+|\omega|\ <\ u/100\,,
 \qquad\text{since}\qquad \delta/z\ \le\ \rho^{-2(J-1)}\ts.
\]
Conversely, for~\eqref{eq:tracecode} take the coefficient~$b$ \ts
of~$\rho$ \ts in the actual tail.  Then \ts $W'=\omega$, and
\ts $d\le9\rho^k$.  The same error estimate and the margin
\ts $1/100$ \ts in Lemma~\ref{digits} give~\eqref{onevar}.
For the initial row use \ts $|T-P-\Delta b|<1/8$ \ts and
\ts $|\omega|<u_m'/8$.  These imply~\eqref{input} and hold for
the code~\eqref{eq:tracecode}.

\smallskip

\subsection{Reusing the last universal variable}
First note that the second test in~\eqref{onevar} is equivalent to
\[
 |\omega|\ <\ 1/(4d)\,,\qquad
 0<\fracp{(q+db)\rho'}<1/2\,,\qquad
 0<\fracp{(q-db)\rho'}<1/2\ts.
\]
In fact, \ts $\delta\pm d\omega\in(-1/4,1/2)$ \ts under the first
bound, so the remaining tests check positivity.  Let~$L$ \ts be an
affine form over~$K$ \ts and let~$I$ \ts be a finite union of intervals
in \ts $[0,1)$ \ts with endpoints in~$K$.  Membership
\ts $\{L\}\in I$ \ts is expressed by
\[
 \forall s\in\Z\quad L-s\notin [0,1)\smallsetminus I\ts.
\]
This works for either choice of each endpoint.  Conjunctions of
these tests reuse~$s$.

Again number the tests by distinct nonnegative integers~$j$.  For
a single universal integer~$Q$ \ts apply test~$j$ \ts at \ts $q=Q-j$
\ts when \ts $q>0$ \ts and \ts $0<\fracp{q\rho'}\le u_{-1}'$.
Choose~$J$ \ts so large that the corresponding arcs for
\ts $\fracp{Q\rho'}$ \ts are disjoint.  This is possible since
the finitely many \ts $\fracp{j\rho'}$ \ts are distinct and the list
of tests is independent of~$J$.  Reserve \ts $Q=0$ \ts for the initial
row.  For \ts $Q>0$ \ts the case that no test applies is a conjunction
of exclusions from the arcs for \ts $j<Q$.  Split into the finitely
many ranges of~$Q$ \ts giving the same list.  Allow \ts $Q<0$
\ts unconditionally.

For \ts $Q\ge0$ \ts we have a fixed list of alternatives
\ts $\exists b\ts\forall s\,F_t(T,Q,b,s)$ \ts including their guards.
Restrict to \ts $|b|<M$, where
\[
 M\ :=\ 10(T+1)+10(A+1)\lceil\rho^{w+1}\rceil(Q+1)\ts.
\]
This suffices by~\eqref{skip} and~\eqref{onevar}, taking \ts $b=0$
\ts if unused.  For \ts $Q=0$ \ts use \ts $P\le T$ \ts for the
code~\eqref{eq:tracecode}.  Now number the alternatives by
\ts $t=0,1,\ldots$ \ts and require
\[
 \exists r\ts\forall s\quad
 \bigvee_t\.\bigl[\,|r-3tM|<M\ \wedge\
             F_t(T,Q,r-3tM,s)\,\bigr]\ts.
\]
The intervals for~$r$ \ts are disjoint, so the same alternative works
for every~$s$.  Since~$t$ \ts is a fixed index, \ts $3tM$ \ts is
linear.  We obtain the prefix \ts $\exists T\ts\forall Q\ts\exists r\ts\forall s$.
All constants in the construction have polynomial bit length and
are computable in polynomial time.  This proves both \ts $\PS$-hardness
claims in Theorem~\ref{hard}.

\medskip

\section{Exponential space with eight variables}\label{large}

For exponential width~$H$ \ts it would be too costly to write
\ts $\rho^H$ \ts in the formula.  Instead we first compare column
numbers, and then distinguish successive rows from more distant rows.

\smallskip

\subsection{Columns}
For an integer \ts $m\ge2$ \ts the congruence
\ts $z\equiv w\bmod m\OO$ \ts means \ts $z-w\in m\OO$, \ts or
equivalently congruence modulo~$m$ \ts in both coordinates in the
basis \ts $1,\rho$.  Write \ts $\operatorname{ord}_m(\rho)$ \ts for
the least \ts $h>0$ \ts with \ts $\rho^h\equiv1\bmod m\OO$.
It exists since~$\rho$ \ts belongs modulo~$m$ \ts to the finite
group of units \ts $(\OO/m\OO)^\times$.

Let \ts $l=\operatorname{ord}_4(\rho)$ \ts and write
\ts $\rho^l=1+2^e v$, with \ts $e\ge2$ \ts and \ts $v\notin 2\OO$.
For an integer parameter \ts $n\ge1$, take the row width
\ts $H=l\ts2^n$.  The row and column of position~$i$ \ts are the
quotient and remainder on division by~$H$.  We claim that
\begin{equation}\label{eq:period}
 u_i\ \equiv\ u_j\pmod {2^{e+n}\OO}
 \qquad\Longleftrightarrow\qquad i\ \equiv\ j\pmod H\ts.
\end{equation}
Indeed, reduction modulo four first forces \ts $l\mid i-j$.
For \ts $a\ge2$, write
\[
 (1+2^a v)^2\ =\ 1+2^{a+1}(v+2^{a-1}v^2)\ts.
\]
The term in parentheses is again outside~$2\OO$.  Taking an odd power
preserves the exact exponent of two in the difference from~$1$.
This proves~\eqref{eq:period}.

Denote either side of~\eqref{eq:period} by \ts $E(i,j)$.
Congruence modulo a fixed~$m$ \ts in~$\OO$ \ts uses two existential quotients,
one per coefficient.  Noncongruence needs just one, by choosing a
coefficient difference~$c$ \ts and requiring \ts $mk<c<m(k+1)$.
In particular the first and last columns are recognized by comparing
with~$u_0$ \ts and~$u_{-1}$, respectively.

\smallskip

\subsection{Two sets of markers}\label{ss:markers}
For the following observation only the meaning of~$E$ \ts is needed.
Choose two disjoint finite sets~$B_0,B_1$ \ts of row starts,
i.e., of positions~$i$ \ts with \ts $E(0,i)$.  We call their elements
\defn{markers}.  Put \ts $B=(B_0,B_1)$.  For \ts $i<j$ \ts define
\begin{equation}\label{eq:pair}
 S_B(i,j)\quad\Longleftrightarrow\quad
 E(i,j)\ \wedge\
 \bigl[\,B_0\cap(i,j]=\varnothing\ \vee\ B_1\cap(i,j]=\varnothing\,\bigr]\ts.
\end{equation}

\smallskip

\begin{lemma}\label{lem:markershift}
Every permitted choice of markers gives \ts $S_B(i,i+H)$ \ts
for all~$i\ge0$.  For any~$R\ge0$ \ts there is a choice such that
\ts $S_B(i,j)$ \ts holds precisely for \ts $j=i+H$ \ts whenever
\ts $0\le i\le R$ \ts and \ts $j>i$.
\end{lemma}

\smallskip

\begin{proof}
There is only one possible row start in~$(i,i+H]$, so one set misses
the interval.  Conversely, mark all row starts through~$R+2H$
\ts alternately in the two sets.  If \ts $i\le R$ \ts and
\ts $j\ge i+2H$, then \ts $(i,j]$ \ts meets both sets.
\end{proof}

\smallskip

Apply Lemma~\ref{digits} to the indicator sequence of each set,
with digit~$1$ \ts at its markers and~$0$ \ts elsewhere.  We denote
each set and its integer code by the same letter.
Enforce the existence of each digit and the two conditions on the sets
by local tests.  Thus we require at least one of the two digits to be
zero at each position.  For each set we also require a zero digit or
the row-start congruence.

For either set~$B_t$, write~$W_j$ \ts for its tail at~$j$.
Only \emph{one} digit witness is needed to test whether an interval
contains a marker.  Indeed,
\begin{equation}\label{mark}
 B_t\cap(i,j]\ne\varnothing
 \qquad\Longleftrightarrow\qquad B_t-W_j\ >\ 3\Delta q_i\ts.
\end{equation}
If the intersection is empty, \eqref{eq:tails} gives \ts $W_i=W_j$
\ts and \ts $B_t-W_i\le5u_i/4$.  Otherwise
\ts $W_i-W_j\ge\rho u_i$ \ts and \ts $B_t-W_i\ge-u_i/4$.
Recall that \ts $\Delta q_i=u_i-u_i'$.

\smallskip

\subsection{Checking the transcript}
Take a fixed \ts $\EX$-complete language and choose~$n$ \ts polynomial
in the input length so the simulation fits into width~$H$.
Guess \ts $T,B_0,B_1\ge0$.  Require digits at every position, and
prescribe the left wall, program and input by~\eqref{input}.
To complete the initial row, include a bit in the alphabet of~$T$
\ts set at position zero.  Require the bit to be copied from each
position to the next, except that it is cleared at each subsequent
row start.  Hence it indicates exactly the first row.
On this row put a right wall in the last column and blanks between
the prescribed prefix and this wall.  The erased symbol has bit zero and every
vertical update clears the bit.

Require the update in~\eqref{update} for all pairs satisfying
\eqref{eq:pair}, with~$j$ \ts in place of~$i+w$.
By Lemma~\ref{lem:markershift} all successive rows obey the transition
rule.  Conversely, given an accepting transcript, take~$R$ \ts at
its last nonzero position and choose markers as in that lemma.
For \ts $i>R$ \ts both the center and target digits are zero, so
any extra pairs satisfy the update.  This also explains why finite
sets of markers suffice on an infinite tape of positions.

\smallskip

\subsection{Counting the variables}
Use two universal integers for the coefficients \ts $q_i,q_j$.
Recall that \ts $q_i$ \ts is the coefficient of~$\rho$ \ts in~$u_i$.
For any candidate \ts $q>0$ \ts one existential integer~$p$ \ts
recovers \ts $z=p+q\rho$ \ts by the condition \ts $0<p+q\rho'<1$.
In the range \ts $0<z'\le u_0'$ \ts an invalid position has a
witness~\eqref{small} using two further integers.

We check the rules by forbidding individual patterns as
in~$\S$\ref{pspace}, including the truth values of the guards in
each pattern.  For the vertical update impose \emph{separately}
for \ts $t=0,1$ \ts and every congruent pair \ts $i<j$
\begin{equation}\label{long}
 B_t\cap(i,j]\ne\varnothing\qquad\text{or}\qquad
 a_j\ =\ f(a_{i-1},a_i,a_{i+1})\ts.
\end{equation}
The two conditions~\eqref{long} say exactly that if either set
misses the interval then the update must hold.  Every
alternative for excluding a forbidden pattern uses at most three
final existential variables.
\begin{enumerate}
\item A digit read at a fixed offset from one position uses~$p$ \ts
there and the two coordinates of~$W$.
\item The marker test~\eqref{mark} uses~$p$ \ts at~$j$ \ts and the
two coordinates of~$W_j$.  The coefficient~$q_i$ \ts is already
available.
\item Failure of \ts $E(i,j)$ \ts uses both recovered coordinates
and one quotient.  Either polarity of a congruence to a constant
uses at most three variables.  For order use \ts $q_i<q_j$, since
\ts $q_i=(u_i-u_i')/\Delta$ \ts increases strictly with~$i$.
\end{enumerate}

As in~$\S$\ref{four}, translate the finitely many tests into disjoint
arcs, this time with the guard \ts $q>0$, \ts $0<z'\le u_0'$.
Apply a test only to a pair carrying its index on both coordinates.
Every genuine pair occurs for each test.  If one index is missing or
the two differ, this can be certified using just
\ts $\lfloor Q_1\rho'\rfloor,\lfloor Q_2\rho'\rfloor$, where
\ts $Q_1,Q_2$ \ts are the universal integers.  For an alternative
involving a single recovery, check its index only on that coordinate.
On a matching pair this uniquely determines the translation to use
on the other coordinate in~\eqref{mark}.  Alternatives using neither recovery
can check both indices.  This works also for the tests involving only
one position.  Treat \ts $(Q_1,Q_2)=(0,0)$ \ts in a separate branch, allowing
only the initial prefix test there.

Thus the prefix is \ts $\exists^3\ts\forall^2\ts\exists^3$.
The number of inequalities is constant, and the modulus in
\eqref{eq:period} has \ts $O_\rho(n)$ \ts bits.
This proves the last hardness assertion in Theorem~\ref{hard}.
The matching upper bound follows from Theorem~\ref{main}(ii), proved
in Section~\ref{auto}.\qed

\medskip

\section{Space lower bounds for arbitrary numbers of blocks}\label{period}
\label{lower}

We now prove the hardness assertions in Theorem~\ref{main}.
It is convenient to allow any number of variables in a block and
count the variables and inequalities separately.  The initial width
is exponential by~\eqref{eq:period}.  With more variables we can
start with a doubly exponential width.

\smallskip

\subsection{Many moduli}
Set \ts $X=2^n$ \ts and require \ts $u_i\equiv u_j\bmod m\OO$ \ts
for every \ts $2\le m\le X$.  Use~$E(i,j)$ \ts for this condition.
It again means \ts $i\equiv j\bmod H$, now with
\begin{equation}\label{eq:lcm}
 H\ :=\ \operatorname{lcm}_{2\le m\le X}\.
           \operatorname{ord}_{m}(\rho)\ts,
\end{equation}
where the order is taken in \ts $(\OO/m\OO)^\times$.
We never need to compute~$H$.

The condition is \ts $\Pi_1$ \ts with \ts $O(n)$ \ts variables and
inequalities.  For its negation choose a coefficient difference~$c$
\ts and integers \ts $m,z,s$ \ts with \ts $2\le m\le X$, \ts
$1\le s<m$ \ts and \ts $c=mz+s$.  To express the product by linear
constraints, start with \ts $(m_0,v_0)=(0,0)$ \ts and use \ts $n+1$
\ts steps of the form
\[
 (m_{a+1},v_{a+1})\ =\
 \begin{cases}
 (2m_a,2v_a)\,,\\
 (2m_a+1,2v_a+z)\ts.
 \end{cases}
\]
Here the two choices form a disjunction.  Require the final pair
to equal \ts $(m,c-s)$.  This works since \ts $v_a=m_a z$ \ts
at every step.

\smallskip

\begin{lemma}\label{lem:many}
For any fixed \ts $1/2<\eta<3/5$, the width in~\eqref{eq:lcm}
satisfies \ts $\log H\gg_{\rho,\eta} X^\eta$.
\end{lemma}

\smallskip

\begin{proof}
Let~$U$ \ts be the matrix of multiplication by~$\rho^l$ \ts on
the basis \ts $1,\rho$, with~$l$ \ts as in~$\S$\ref{large}.
It has determinant one, eigenvalues \ts $\rho^l,\rho^{-l}$, and
\ts $U\equiv I\bmod4$.  Its order modulo~$p$ \ts is the order of
\ts $\rho^l$ \ts modulo~$p\OO$, and so divides~$H$ \ts for~$p\le X$.

We use Kurlberg and Rudnick~\cite[$\S$6, Proposition~16 and proof of
Theorem~14]{KR}.  For \ts $\gg X/\log X$ \ts primes~$p\le X$
\ts there is a prime \ts $q>X^\eta$ \ts dividing
\ts $p-\chi(p)$, where~$\chi(p)$ \ts is the Legendre symbol of the
discriminant \ts $(\operatorname{tr}U)^2-4$ \ts modulo~$p$.
Exclude the finitely many primes dividing twice the discriminant.
If it is a square modulo~$p$, then \ts $\chi(p)=1$ \ts and the
eigenvalues lie in the field \ts $\mathbb F_p=\Z/p\Z$.  Otherwise
\ts $\chi(p)=-1$ \ts and the Frobenius map \ts $x\mapsto x^p$ \ts
interchanges the two reciprocal eigenvalues in the quadratic extension.
In either case the eigenvalues raised to \ts $p-\chi(p)$ \ts equal
one.  Since they are distinct, the order of~$U$ \ts divides this exponent.

We need the large \emph{prime divisor} of the order.  If~$q$ \ts
fails to divide it, the order is at most \ts $Y=(X+1)/X^\eta$.
There are only \ts $O_U(Y^2)=o(X/\log X)$ \ts such primes, by
\cite[Lemma~15]{KR}.  Indeed, each divides one of the nonzero
integers \ts $\det(U^a-I)$ \ts for \ts $1\le a\le Y$, whose logarithmic
sizes sum to \ts $O_U(Y^2)$.

Each~$q$ \ts occurs for at most \ts $2(X/q+1)=O(X^{1-\eta})$
\ts integers~$p$, since \ts $p\equiv\pm1\bmod q$.
Thus~$H$ \ts has \ts $\gg X^\eta/\log X$ \ts distinct prime divisors
greater than~$X^\eta$.  Taking logarithms gives the claim.
\end{proof}

\smallskip

\subsection{The first shift}
For either choice of~$E$ \ts we can check the simulation of
Section~\ref{large} in three blocks.  First, validity of each code
is a \ts $\Pi_2$ \ts condition.  An invalid code has a genuine
position with no digit witness, a \ts $\Sigma_2$ \ts condition by
Lemma~\ref{powers}.  On valid codes any violation of a fixed local
rule is \ts $\Sigma_2$.  Guess the offending positions and witnesses
for their digits, and check position validity universally.
Either polarity of~$E$ \ts can also be included, since~$E$ \ts
is~$\Pi_1$.  In particular, the restrictions on the two sets of
markers are \ts $\Pi_2$, and \ts $S_B(i,j)$ \ts in~\eqref{eq:pair}
is \ts $\Sigma_2$ \ts by~\eqref{mark}, including position validity.
Indeed, to certify that one set misses the interval, guess its digit
witness at~$j$ \ts and require \ts $B_t-W_j\le3\Delta q_i$.
Uniqueness of the witness is essential here.
The initial prefix uses only existential witnesses.  Thus guessing
the codes and excluding all violations gives a \ts $\Sigma_3$
\ts sentence even for~\eqref{eq:lcm}.

\smallskip

\subsection{Increasing the width}
We adapt the binary counter used in the classical lower bounds
for the weak monadic second order theory of one successor
\cite{Mey,Sto}.  See also Reinhardt~\cite{Rei} and
\cite[Lemma~6.2]{HNP}.  Put
\[
 h_0\ :=\ H\,,\qquad h_{j+1}\ :=\ h_j\ts 2^{h_j}\ts.
\]

\smallskip

\begin{lemma}\label{jump}
For \ts $j\ge1$, the relation \ts $y=x+h_j$ \ts on positions has
a \ts $\Sigma_{j+2}$ \ts definition \ts $S_j(x,y)$ \ts including
validity of the two positions.  The numbers of variables and
inequalities are \ts $O_\alpha(j+1)$ \ts for~\eqref{eq:period}
and \ts $O_\alpha(j+n)$ \ts for~\eqref{eq:lcm}.
\end{lemma}

\smallskip

\begin{proof}
Put \ts $h=h_{j-1}$.  We use pairs \ts $(z,w)$ \ts with
\ts $w=z+h$.  At \ts $j=1$ \ts guess the two permitted sets of
markers and use~$S_B(z,w)$ \ts for the pair test.  By
Lemma~\ref{lem:markershift} this includes every required pair, and
we can arrange that it is exact for every \ts $z\le y$.
For \ts $j>1$ \ts use~$S_{j-1}(z,w)$.

Require \ts $x<y$ \ts and guess a word of triples of bits
\ts $(M_t,C_t,F_t)$ \ts with a valid code, using the all-zero triple
for digit zero.  We want~$M$ \ts to mark the starts of blocks of
length~$h$, and~$C$ \ts to list in order the \ts $h$-bit words
from zero to all ones, least significant digit first.  Set
\ts $M_x=M_y=1$ \ts and \ts $F_{y-1}=1$.  On \ts $x\le t<y$ \ts
require
\[
 F_t\ =\
 \begin{cases}
 C_t &\text{if}\ \ M_t=1\ts,\\
 C_t\wedge F_{t-1} &\text{if}\ \ M_t=0\ts.
 \end{cases}
\]
Thus~$F_t$ \ts indicates that every digit so far in the current
block is one.  At each interior mark \ts $x<t<y$ \ts require
\ts $F_{t-1}=0$, to prevent overflow.

For every pair passing the pair test with \ts $x\le z\le y$,
impose the following three conditions together.
\begin{enumerate}
\item If \ts $z=x$, then \ts $C_t=0$ \ts for \ts $x\le t<w$ \ts
and \ts $M_t=0$ \ts for \ts $x<t<w$.
\item If \ts $w\le y$, then \ts $M_w=M_z$.
\item If \ts $w<y$, then \ts $C_w=C_z\mathbin{\mathrm{xor}} b_z$,
where \ts $\mathrm{xor}$ \ts denotes addition modulo two and
\ts $b_z=1$ \ts at a mark, \ts $b_z=F_{z-1}$ \ts otherwise.
\end{enumerate}
Only the true pairs are needed for necessity.  The first condition
at \ts $(x,x+h)$ \ts forces \ts $y\ge x+h$ \ts because~$y$ \ts
is marked.  The second now forces the marks in \ts $[x,y]$ \ts
to occur exactly at \ts $x,x+h,x+2h,\ldots,y$.
The third adds one to each word to get the next, with~$b_z$ \ts
as the incoming carry.  The first word is zero, the last is all
ones, and no earlier word can be all ones.  There are therefore
exactly \ts $2^h$ \ts words.  Conversely this list of words and
the indicated marks and bits satisfy the conditions, choosing the
pair test exact up to~$y$ \ts at the first step.

To keep the size linear, write the existence of a violation as
\emph{one} occurrence of the pair test conjoined with a disjunction
of the three failures, guessing~$t$ \ts when needed.
This is \ts $\Sigma_{j+1}$, since the local failures are
\ts $\Sigma_2$.  Negate and prefix the existential code choices.
All other checks fit in these \ts $j+2$ \ts blocks.  Only constantly
many variables and inequalities are added at each step after the
base.  This proves the lemma.
\end{proof}

\smallskip

\subsection{Completing the reduction}
Take \ts $j=r-3$ \ts and use width~$h_j$.  The case \ts $j=0$ \ts
was handled above.  For \ts $j\ge1$ \ts guess a position~$w$ \ts
with \ts $S_j(0,w)$ \ts and a valid code~$T$ \ts for the transcript
of~$\S$\ref{ss:machine}.  As before, impose the \ts $\Pi_2$ \ts
condition that every position has a digit.
Prescribe the program and input by~\eqref{input}.  Require blanks
thereafter up to a right wall at~$w-1$.  These conditions on the
initial row use only comparisons with the input endpoint and with
\ts $w-1$.  Check~\eqref{update} by forbidding a pair of positions
with \ts $S_j(x,y)$ \ts and a wrong update.  The forbidden pair
condition is \ts $\Sigma_{j+2}$, so its negation, the positive test
\ts $S_j(0,w)$ \ts and the leading existential witnesses give
\ts $\Sigma_{j+3}$.  Only two copies of the shift occur.

By Lemma~\ref{jump} the total number of variables and inequalities
is linear in~$r$ \ts for a single modulus, and linear in \ts $r+n$
\ts for the variable modulus.  For~\eqref{eq:period} we have
\ts $h_j\ge E_{j+1}(n)$.
For~\eqref{eq:lcm}, Lemma~\ref{lem:many} gives
\ts $h_j\ge E_{j+2}(\lfloor cn\rfloor)$ \ts with some \ts $c>0$
\ts for all sufficiently large~$n$.  Taking~$n$ \ts a sufficiently
large polynomial in the original input length~$\ell$ \ts proves
both hardness assertions of Theorem~\ref{main}.  In the first case
the number of variables and inequalities is \ts $O_\alpha(r)$,
with a uniform constant by the fixed interpreter construction.

\smallskip

Finally, for fixed~$r$ \ts the resulting bit length~$N$ \ts is
\ts $O_{\alpha,r}(n+\ell)$ \ts for~\eqref{eq:period} and
\ts $O_{\alpha,r}(n\log(n+2)+\ell)$ \ts for~\eqref{eq:lcm}.
Indeed, each step of the variable modulus test uses constantly many
variable names of \ts $O(\log(n+2))$ \ts bits.  The input word has
\ts $\ell+O(1)$ \ts symbols for a fixed decider.

For \ts $a=r-2$ \ts or \ts $a=r-1$, take a language in
\ts $\DS(E_a(\ell))$ \ts outside
\ts $\DS(E_a(\lfloor\ell/2\rfloor))$ \ts by the deterministic space
hierarchy theorem~\cite{Gef}.  Use \ts $n=3\ell+O(1)$ \ts in the
first reduction and \ts $n=\lceil 3\ell/c\rceil+O(1)$ \ts in the
second, absorbing the simulation overhead.  The reductions use only
polynomial space.  By the length bounds, for sufficiently small
\ts $\delta>0$ \ts the restricted and unrestricted problems lie
outside, respectively,
\[
 \DS\bigl(E_{r-2}(\lfloor\delta N\rfloor)\bigr)
 \qquad\text{and}\qquad
 \DS\bigl(E_{r-1}(\lfloor\delta N/\log_2(N+2)\rfloor)\bigr)\ts.
\]
Indeed, membership in either class would put the corresponding
language in \ts $\DS(E_a(\lfloor\ell/2\rfloor))$.

\medskip


\section{Lattice points in the two embeddings}\label{short}\label{geom}

The upper bounds have a common geometric ingredient.  Consider many
systems of inequalities with the same parameters.  We show that one
can replace the parameters by short sums of powers of a quadratic unit,
preserving the answers to \emph{all} the feasibility questions.  We use
this twice.  For the automata we count the possible lists of answers.
For two quantifier blocks we use the short sums as certificates.

\smallskip

\subsection{Notation and statement}
Recall that \ts $K=\Q(\alpha)$, \ts $\OO=\Z[\rho]$ \ts and
\ts $\rho>1$ \ts is a fixed quadratic unit with \ts $\rho'=1/\rho$.
Conjugate vectors and matrices entrywise, and affine forms
by conjugating their coefficients.  Thus for \ts $F(x)=ax+b$
\ts we have \ts $F'(x')=a'x'+b'=(F(x))'$.  Vector inequalities
are coordinatewise and \ts $\|x\|_\infty:=\max_i|x_i|$.
The two embeddings identify~$\OO$ \ts with the lattice
\[
 \Lambda\ :=\ \{(z,z'):z\in\OO\}
 \ =\ \Z(1,1)+\Z(\rho,\rho')\ \subset\ \R^2\ts.
\]
For \ts $z\in\OO$, put \ts $\operatorname{ht}(z):=\max\{|z|,|z'|\}$,
and use the largest entry height for vectors and matrices over~$\OO$.

Throughout this section the dimensions are fixed.
Let \ts $M\ge 2$ \ts be an integer.  We say \defn{polynomial} for
\ts $M^{O(1)}$ \ts and \defn{constant} for \ts $O(1)$, independently
of~$M$.  A coefficient in \ts $K$ \ts has polynomial height if it is
of the form \ts $a/q$, where \ts $a\in\OO$ \ts has polynomial height
and \ts $q$ \ts is a polynomially bounded positive integer.
Equivalently, both rational coordinates in the basis \ts $1,\rho$ \ts
have \ts $O(\log M)$ \ts bits.  These bounds persist under a constant
number of field operations, by the norm identity \ts $a^{-1}=a'/(aa')$
\ts for \ts $a\ne 0$.  In particular, they hold for minors, solutions
of nonsingular systems and coefficients of basis expansions in fixed
dimension.  We will repeatedly use the norm bound
\[
 z=a/q\ne0\quad\Longrightarrow\quad
 |z|\ \ge\ \frac{1}{q^2|z'|}\ts,
\]
since \ts $aa'$ \ts is a nonzero integer.

A \defn{sparse expression} is a sum
\begin{equation}\label{sparse}
 v \ := \ \sum_{j=1}^s \. c_j \ts \rho^{e_j}\ts,
 \qquad c_j\in K,\quad e_j\in\Z_{\ge 0}\ts,
\end{equation}
where \ts $s$ \ts is constant and the coefficients have polynomial
height.  The exponents may be arbitrarily large.  We call this
expression \defn{short} when the exponents also have \ts $O(\log M)$
\ts bits.  We use these terms coordinatewise, with uniform bounds.

\smallskip

\begin{lemma}[{\rm \defn{Simultaneous replacement}\ts}{}]\label{patterns}
Fix \ts $p,d$ \ts and a bound on the number of rows.  For
\ts $X\in\OO^p$ \ts with \ts $X_1=1$ \ts and \ts $\|X'\|_\infty\le M$,
consider the family of tests
\begin{equation}\label{queries}
 \exists \. Y\in\OO^d \qquad
 A Y \,\le\, B X,\qquad C'Y' \,\le\, D_1'X',\qquad
 \|Y'\|_\infty \,\le\, M\ts.
\end{equation}
Any rows of the first two systems may be strict.  The matrices have
entries in \ts $\OO$ \ts of height at most~$M$.  The pair \ts $(A,C)$
\ts ranges over a constant number of choices, while \ts $B,D_1$ \ts
may vary freely.

For every such \ts $X$ \ts there is a short \ts $\widehat X$ \ts
satisfying the same parameter bounds and giving the same answers to
all tests~\eqref{queries}.  In particular, the number of distinct
vectors of answers is at most \ts $M^{O(1)}$\ts.
\end{lemma}

\smallskip

The constants depend only on the field and unit, the dimensions, the row
bound and the number of choices of \ts $(A,C)$.  We can also preserve
signs of any affine forms of uniformly polynomial height in \ts $X$ \ts
and separately in~$X'$, with constants depending on this additional
height bound.  This includes tighter bounds on the conjugate coordinates.
The proof works equally well with any fixed quadratic order containing
\ts $\rho$, \ts for example \ts $\Z[\sqrt D]$.  We use that the
two embeddings give a lattice of rank two, conjugation preserves
the order and the order contains the unit and its inverse.

\smallskip

Here is the idea in one dimension.  The test asks whether a rectangle
\ts $I\times J$ \ts contains a point of the lattice \ts $(y,y')$.
Multiplication by~$\rho$ \ts stretches one coordinate and contracts
the other, preserving both the lattice and area.  Thus a sufficiently
large area guarantees a lattice point, however narrow the rectangle.
For a rectangle of bounded area we can make both sides bounded by
a change of scale.  Its location can still be arbitrarily far from
the origin.  We will approximate the location by a lattice point and
enumerate the possible differences.  In higher dimension we do this
in one coordinate at a time.  For a family of rectangles the essential
point is to use only constantly many scales, chosen for the entire
family.

\smallskip

\subsection{Shortening the exponents}
The following observation explains why large powers cause no difficulty
in comparing sparse expressions.

\smallskip

\begin{lemma}\label{compress}
Let a constant number of elements of \ts $\OO$ \ts be given by sparse
expressions.  They can be made short while preserving all of the
following data.
\begin{enumerate}
\item Signs of affine forms of uniformly polynomial height in these
elements, and separately in their conjugates.
\item Their residues modulo \ts $q\OO$ \ts for a constant number of
polynomially bounded integers~$q\ge 1$.
\end{enumerate}
A constant number of prescribed exponents of \ts $O(\log M)$ \ts bits
may be kept fixed.  On short expressions, membership in~$\OO$,
any one sign and any one residue are computable in time polynomial
in~$\log M$.
\end{lemma}

\smallskip

\begin{proof}
Include the exponent zero and all prescribed exponents in the ordered
list of exponents.  Cut the list at every gap larger than \ts $c\log M$
\ts for a sufficiently large constant~$c$.  Expand a given affine form
as a sum of powers.  Divide the contribution of each group by the
power with its least exponent.  The result has polynomially bounded
conjugate and denominator, since all the remaining powers have
nonnegative exponents.  If nonzero, it has absolute value at least
\ts $M^{-O(1)}$ \ts by the norm.  Thus the highest nonzero group
determines the sign.  For a conjugate form the lowest nonzero group determines the sign,
by factoring out the conjugate power with the largest exponent in
each group and applying the same norm estimate.
Consequently the signs depend only on the order of the groups and
the differences within each group.  The latter are \ts $O(\log M)$,
so the normalized sums can be evaluated exactly with \ts $O(\log M)$
\ts bits.

\smallskip

Let \ts $m$ \ts be twice the product of all coefficient denominators
in the given expressions and all required moduli.  It suffices to keep
each power unchanged modulo \ts $m\OO$, since after division by the
denominators this preserves integrality and the desired residues.
The order of \ts $\rho$ \ts in \ts $(\OO/m\OO)^\times$ \ts is at most
\ts $m^2$.  Above the largest fixed exponent replace each large gap
by a congruent gap modulo this order, still larger than \ts $c\log M$
\ts and at most \ts $c\log M+m^2$.  This gives the required exponents.
For short expressions the modular tests use repeated squaring after
clearing denominators.  The order itself is never needed in the
algorithm.
\end{proof}

\smallskip

\subsection{Two polyhedra}
A \defn{polyhedron} is an intersection of finitely many closed
half-spaces.  For a row \ts $ay\le b_j$ \ts the vector~$a$ \ts is its
\defn{normal}, and \ts $b_j-ay$ \ts is the \defn{slack} at~$y$.
The row is \defn{tight} at~$y$ \ts if its slack is zero.
A vertex is a feasible point with a full set of linearly independent
tight normals.  We also allow strict rows, indicating when we replace
them by weak inequalities.

Consider a single feasibility problem
\begin{equation}\label{poly}
 Y\in\OO^d,\qquad
 Y\in P \ := \ \{y\in\R^d\,:\,Ay\le b\},\qquad
 Y'\in Q \ := \ \{z\in\R^d\,:\,C'z\le e'\}\ts.
\end{equation}
Here \ts $A,C$ \ts have polynomially many rows of polynomial height.
The right sides \ts $b,e$ \ts are over~$K$.
A vector with polynomially many entries is sparse
if each coordinate is sparse with the same bounds.  Include coordinate
bounds \ts $|z_j|\le M_0$ \ts in~$Q$, where \ts $M_0$ \ts is a
polynomially bounded positive integer.  We allow specified rows to
be strict.  We can assume \ts $P$ \ts contains no line by intersecting
with the closed orthants in turn, i.e., by imposing either
\ts $y_i\ge0$ \ts or \ts $y_i\le0$ \ts for each coordinate.

Rows with zero normal are tested directly.  Discard an impossible
system and remove the remaining rows with zero normal.  Temporarily relax all strict rows,
using \ts $P,Q$ \ts for the resulting closed polyhedra.  Discard
the test as infeasible if either is empty.
For a row \ts $a y\le b_j$ \ts call \ts $\sup_{y\in P}(b_j-ay)$
\ts its \defn{maximum slack}, possibly infinite.  Define maximum
slacks in~$Q$ similarly.  A finite maximum occurs at a vertex,
since the polyhedra contain no line.  A strict row of zero maximum
slack gives infeasibility.  A weak row of zero maximum slack gives
an equation on~$Y$, using injectivity of conjugation for a row
of~$Q$.  We explain how to eliminate such an equation below.

\smallskip

Assume now all maximum slacks are positive.  On each side, order
the rows by increasing maximum slack, breaking ties by row index.
Greedily retain independent normals.  These span the row space
since there is no line.  Take their successive spans and pull the
second list back by conjugation.  We obtain two complete flags
\ts $(F_i)$ \ts and \ts $(G_j)$ \ts in~$K^d$.  A \defn{complete flag}
is a chain \ts $0=F_0\subset F_1\subset\cdots\subset F_d=K^d$
\ts with \ts $\dim F_i=i$.

We need a basis adapted to both flags, possibly in different orders.
In other words, each space in either flag must be spanned by a subset
of the same basis.
For each~$i$, the images of \ts $F_i\cap G_j$ \ts in
\ts $F_i/F_{i-1}$ \ts increase from zero to the whole quotient as
\ts $j$ \ts increases.  At the first nonzero image choose a vector
in \ts $F_i\cap G_j$ \ts outside~$F_{i-1}$.  The chosen vectors
form a basis adapted to~$(F_i)$.  Exactly \ts $j$ \ts of them have
been chosen by step~$j$ in the second flag, since
\[
 \sum_{i=1}^d \. \bigl(\dim(F_i\cap G_j)-\dim(F_{i-1}\cap G_j)\bigr)
 \ = \ j\ts.
\]
Those vectors span~$G_j$, as desired.

Let \ts $T$ \ts have these vectors as rows.  Solving the fixed-size
systems and clearing denominators gives \ts $T$ \ts and its expansions
in both greedy bases with entries in \ts $\OO$ \ts of polynomial
height.  Make one choice for each pair of ordered bases.  For each
\ts $T_i$ \ts let \ts $\sigma_i,\tau_i$ \ts be the maximum slacks of
the greedy rows at which it enters the respective flags.  Note that
\ts $\tau_i\le 2M_0$, since the coordinate bounds already supply a
spanning family with maximum slacks at most~$2M_0$.

\smallskip

\begin{lemma}\label{boxes}
There is a polynomially bounded \ts $K_0\ge1$, independent of the
right sides, with the following properties.
\begin{enumerate}
\item If \ts $\sigma_i<\infty$, then for all \ts $y\in P$ \ts and
\ts $z\in Q$ \ts we have
\begin{equation}\label{outer}
 |T_i y-b_i^*| \ \le \ K_0\ts\sigma_i\ts,\qquad
 |T_i'z-(e_i^*)'| \ \le \ K_0\ts\tau_i\ts,
\end{equation}
where \ts $b_i^*,e_i^*$ \ts are the linear combinations of \ts $b,e$
\ts given by the two expansions of~$T_i$.
\item The polyhedra \ts $TP$ \ts and \ts $T'Q$ \ts contain boxes
of coordinate half-widths \ts $\sigma_i/K_0$ \ts and
\ts $\tau_i/K_0$, satisfying the original strict rows as well.
Replace infinite slacks here by a common arbitrarily large power
of~$\rho$ exceeding all finite slacks.  If \ts $b,e$ \ts are sparse,
the first center and the conjugate of the second can be chosen sparse.
\end{enumerate}
\end{lemma}

\smallskip

\begin{proof}
For~(i), expand \ts $T_i$ \ts in the greedy rows up to its flag index.
Every row used has maximum slack at most~$\sigma_i$.  Replacing
its value at~$y$ by its right side gives the first bound, and the
conjugate calculation gives the second.

\smallskip

For~(ii), let \ts $s_j$ \ts be the maximum slack of row~$j$ in~$P$,
truncated as above, and let \ts $m$ \ts be the number of rows.
The system with right sides \ts $b_j-s_j/m$ \ts is feasible.
Indeed, average one point of~$P$ per row attaining at least the
specified slack in that row.  Choose a vertex of this smaller
polyhedron as center in the original coordinates.  If \ts $b$ \ts
is sparse, so are the finite maximum slacks by the vertex formula,
hence also the chosen center, which uses only \ts $d$ \ts tight rows.

Each row~$j$ is a linear combination of the adapted rows with
\ts $\sigma_i\le s_j$, since these span at least the greedy flag
at its turn.  The coefficients have polynomial height.  Thus changing
the adapted coordinates by at most \ts $\sigma_i/K_0$ \ts costs at
most \ts $s_j/(2m)$ \ts of slack for sufficiently large~$K_0$.
The argument in~$Q$ is the same.
\end{proof}

\smallskip

\subsection{Rounding and elimination}
Fix an integer~$R$ \ts so that every point of~$\R^2$ \ts is within
sup norm distance~$R$ \ts of~$\Lambda$.  Such an~$R$ \ts exists by
rounding the two coordinates in the lattice basis to nearest integers.
For
\ts $u=\rho^a$, \ts $a\in\Z$, and any pair of real numbers
\ts $(v,w)$, there exists \ts $z\in\OO$ \ts with
\begin{equation}\label{round}
 |z-v| \ \le \ R\ts u\ts,\qquad
 |z'-w| \ \le \ R/u\ts.
\end{equation}
Indeed, approximate \ts $(v/u,wu)$ \ts in the lattice and multiply
by~$u$.

We will use the following observation about sparsity.  Suppose
\ts $a\ge0$, \ts $v$ \ts and \ts $w'$ \ts are sparse, and \ts $w\in K$.
Any \ts $z\in\OO$ \ts satisfying~\eqref{round} is sparse, even with
a polynomial factor in place of~$R$.  Write \ts $v_{\ge a}$ \ts for
the terms of~$v$ with exponents at least~$a$, and \ts $(w')_{<a}$
\ts for the terms of~$w'$ with exponents less than~$a$.  Then
\[
 \bigl(z-v_{\ge a}-(w')_{<a}\bigr)/u
\]
has polynomial height.  The low powers have absolute value at most
\ts $u$, and the high powers have conjugate absolute value at most
\ts $1/u$.  The denominator stays polynomial since \ts $u$ \ts is a
unit.  This proves the observation.

\smallskip

There is a uniform polynomially bounded integer \ts $L$ \ts such
that~\eqref{poly} is feasible whenever
\begin{equation}\label{eq:large-boxes}
 \sigma_i\ts\tau_i \ > \ L \qquad\text{for all}\quad 1\le i\le d\ts.
\end{equation}
To see this, put \ts $h:=|\det T\cdot(\det T)'|$\ts.  The adjugate
identity gives \ts $h\OO^d\subseteq T\OO^d$.  Take
\[
 L \ > \ \max\bigl\{(2M_0)^2,\,(\rho h R K_0)^2\bigr\}
\]
uniformly over the possible~$T$.  Truncate infinite slacks sufficiently
high to preserve~\eqref{eq:large-boxes}.  In each coordinate round
\ts $\sqrt{\sigma_i/\tau_i}$ \ts up to a power \ts $u$ \ts of~$\rho$,
so \ts $u\ge1$.  Apply~\eqref{round} to the center coordinates of
the boxes in Lemma~\ref{boxes}(ii) divided by~$h$.  After multiplying
back by~$h$, the two errors are at most \ts $\sigma_i/K_0$ \ts and
\ts $\tau_i/K_0$, respectively.  These choices are independent in
\ts $h\OO^d$.  Applying \ts $T^{-1}$ \ts gives a solution, sparse if
\ts $b,e$ \ts are sparse, by the observation above.

\smallskip

In the other cases we reduce the dimension.  Given an equation
\ts $aY=S$ \ts with \ts $0\ne a\in\OO^d$ \ts of polynomial height and
\ts $S\in\OO$, permute the coordinates so that \ts $a_d\ne0$, and
call \ts $q:=|a_d a_d'|$ \ts the pivot modulus.  For \ts $j<d$ \ts enumerate representatives
\ts $r_j$ \ts modulo \ts $q\OO$ \ts using the two integer coordinates
modulo~$q$.  These cover the classes modulo \ts $a_d\OO$ \ts since
\ts $q\OO\subseteq a_d\OO$.  If \ts $S-\sum_{j<d}a_jr_j$ \ts is in
\ts $a_d\OO$, substitute
\begin{equation}\label{subst}
 Y_j \ = \ r_j+a_d Z_j \quad(j<d)\ts,\qquad
 Y_d \ = \ \frac{S-\sum_{j<d}a_j r_j}{a_d}
         \. - \. \sum_{j<d} a_j Z_j\ts.
\end{equation}
As the residues vary this gives all solutions over~$\OO$.
The divisibility test uses only \ts $S$ \ts modulo~$q\OO$.
Apply~\eqref{subst} to both embeddings, clearing denominators by~$q$.
The new normals depend only on \ts $a$ \ts and the old normals.
The linear part is injective, so the first polyhedron still contains
no line.  The first \ts $d-1$ \ts equations give polynomial bounds
on \ts $|Z_j'|$ \ts which we include explicitly.

\smallskip

\begin{lemma}\label{point}
If~\eqref{poly} is feasible and \ts $b,e$ \ts are sparse, there is
a sparse solution.  If the expressions for \ts $b,e$ \ts use a
constant number of distinct exponents of \ts $O(\log M)$ \ts bits,
there is a short solution.
\end{lemma}

\smallskip

\begin{proof}
Induct on~$d$, the case \ts $d=0$ \ts being immediate.
A weak row of zero maximum slack gives an equation with sparse right
side.  After clearing denominators use~\eqref{subst} and induction.
The case~\eqref{eq:large-boxes} was settled by rounding.

Otherwise, fix a solution~$Y$ and an index~$i$ with
\ts $\sigma_i\tau_i\le L$.  Round \ts $\max(1,\sigma_i)$ \ts up to
a power \ts $u=\rho^a$.  Then \ts $\sigma_i\le u$ \ts and
\ts $\tau_i\le \rho\ts\max(L,2M_0)/u$.  By~\eqref{outer} and the
observation following~\eqref{round}, \ts $T_iY$ \ts is sparse.
Fix this value as the right side of an equation and use~\eqref{subst}
and induction.  The number of terms stays constant since the depth
is fixed.  For the last assertion adjoin the distinct powers occurring in
\ts $b,e$ \ts as extra coordinates.  Apply Lemma~\ref{compress} to
this enlarged tuple, fixing those exponents and preserving all row
signs in the original system.
\end{proof}

\smallskip

\subsection{Proof of Lemma~\ref{patterns}}
Fix the original~$X$.  We enlarge it by a constant number of elements
of~$\OO$, some required to be nonnegative powers of~$\rho$.
We record linear signs in the enlarged tuple and separately in its
conjugate, and residues modulo a constant number of polynomially
bounded integers.  Our goal is that \emph{every} tuple with the same
data give exactly the same answers.  The main point is to do this
for all tests at once.

\smallskip

\noindent
\emph{Real feasibility.} \ts
Work by decreasing the dimension~$d$.  At each step the family has
polynomially many tests with constantly many rows each, a constant
list of pairs of normal matrices and a common parameter tuple~$X$
of constant dimension.  This holds initially since there are only
polynomially many elements of \ts $\OO$ \ts of height at most~$M$.
At subsequent steps we allow all heights and conjugate bounds to
increase by fixed powers of~$M$.  Initially split the first
polyhedron of each test into its intersections with the closed
orthants, taking a disjunction over these choices.

Record the signs which evaluate zero normals, decide emptiness of
the relaxed polyhedra and order the maximum slacks.  Indeed one
enumerates intersections of independent tight rows, tests feasibility
and compares slacks at feasible vertices.  On a nonempty polyhedron \ts $Ay\le b$ \ts the maximum slack of
a row with normal~$a$ \ts is infinite precisely when some direction
\ts $v$ \ts satisfies \ts $Av\le0$ \ts and \ts $av<0$.  This depends
only on the normals.  Thus the signs are linear in \ts $X$ \ts or in~$X'$,
and select the expressions for all finite maximum slacks.
At dimension zero this finishes the procedure.
Otherwise discard infeasible real systems and impossible strict
rows as above.  For each system with a weak row of zero maximum slack, set aside
the resulting equation for elimination.
For the remaining systems fix the adapted bases by the recorded orders.

\smallskip

\noindent
\emph{Common powers.} \ts
Each finite \ts $\sigma_i$ \ts is a linear form \ts $aX$ \ts with
coefficients of polynomial height, by the vertex calculation.
Order all such rows \ts $a$ \ts from the entire family by increasing
\ts $|aX|$ \ts and greedily retain independent rows over~$K$.
We retain at most as many rows as there are coordinates of~$X$.
Each value is at most
a polynomial factor times the most recent retained value at or
before it.  Indeed, the row is in the span of those already retained
through its turn and the expansion coefficients have polynomial height.
Round each retained value, raised to at least one, up to a power
of~$\rho$, and include~$1$.

For each finite \ts $\sigma_i$ \ts take the power \ts $u$ \ts
from the most recent retained value, so \ts $u=1$ \ts if
\ts $\sigma_i\le 1$.
For a uniform polynomially bounded integer~$F$ record the linear
conditions
\begin{equation}\label{scales}
 \sigma_i \ \le \ F u\ts,\qquad
 \text{either}\quad u=1 \qquad\text{or}\qquad u\le F\sigma_i\ts,
\end{equation}
recording which alternative holds.  This is possible by the preceding
estimate.  Compare \ts $\tau_i$ \ts with \ts $G u'$ \ts for an integer
\ts $G\ge\max(2M_0,FL)$ \ts of polynomial size and record the sign.
If \ts $\tau_i>G u'$, then \ts $u>1$ \ts since \ts $\tau_i\le 2M_0$.
By~\eqref{scales} we have \ts $\sigma_i\tau_i>(u/F)G u'\ge L$.  If this happens at every finite
\ts $\sigma_i$, the test is feasible by~\eqref{eq:large-boxes}.
This remains true after any replacement preserving the recorded data.

\smallskip

\noindent
\emph{Reduction in dimension.} \ts
For each of the common powers \ts $u$ \ts append to \ts $X$ \ts both
\ts $u$ \ts and a vector \ts $\xi$ \ts over~$\OO$ with
\[
 |\xi_j-X_j| \ \le \ R u\ts,\qquad
 |\xi_j'| \ \le \ R u'\ts.
\]
Use~\eqref{round} and record these inequalities.  Call the enlarged
tuple \ts $\widetilde X$.

For each remaining test with positive maximum slacks choose an
index~$i$ with
\ts $\sigma_i\le F u$ \ts and \ts $\tau_i\le G u'$.
Write \ts $b_i^*=b_*X$ \ts and \ts $e_i^*=e_*X$ \ts in~\eqref{outer},
with integral rows \ts $b_*,e_*$ \ts over~$\OO$.  Any solution satisfies
\begin{equation}\label{cut}
 T_iY \ = \ b_*\ts\xi \. + \. e_*(X-\xi) \. + \. u\gamma\ts,
 \qquad \gamma\in\OO,\quad \operatorname{ht}(\gamma)\le M^{O(1)}.
\end{equation}
Indeed, \ts $b_*\xi+e_*(X-\xi)$ \ts differs from \ts $b_*X$ \ts
by at most a polynomial multiple of~$u$, and its conjugate differs
from \ts $e_*'X'$ \ts by at most a polynomial multiple of~$u'$.
Now use~\eqref{outer} and divide by the unit~$u$.
Thus we can disjoin over polynomially many values of~$\gamma$.
Conversely each added equation only restricts the original test.

Apply~\eqref{subst} to~\eqref{cut} and to the equations from tight
weak rows.  The possible left sides come from a constant list, since
the bases depend only on the normal matrices and their row orders.
The right sides are integral linear forms in~$\widetilde X$.
Record the residues of \ts $\widetilde X$ \ts for the constant list
of pivot moduli~$q$.  Each divisibility test now has the same outcome under every
replacement.  Keep all successful substitutions.  The resulting
systems in dimension \ts $d-1$ \ts have the required form, since
the new normals are independent of the right sides, the residues
and~$\gamma$.  Use uniform polynomial bounds on the conjugate
coordinates of the enlarged tuple and of the new unknowns.

Repeat with this common family.  At each level a test that was not
decided outright is equivalent to the disjunction of its retained
tests at the next level.  Reading back from dimension zero proves
the assertion about all answers.

\smallskip

\noindent
\emph{Replacement.} \ts
Fix temporarily the values of the appended powers.  All the recorded
signs, including the original parameter bounds and any additional
prescribed signs, give one system
of type~\eqref{poly} on the remaining parameters.  Its right sides
are sparse.  To implement the residues write each parameter as
\ts $r+qZ$, using the product \ts $q$ \ts of all pivot moduli
and its original residue~$r$ of polynomial height.  Include the implied
polynomial conjugate bounds on~$Z$.  This system is feasible by
construction.  Lemma~\ref{point} gives a sparse solution.  Recover
the parameters and use Lemma~\ref{compress} on them and the powers
together, preserving integrality, signs and residues.  Each appended
power remains a power.  This proves the replacement assertion.
Since an entire short tuple takes \ts $O(\log M)$ \ts bits,
there are at most \ts $M^{O(1)}$ \ts answer vectors, as claimed.
\hfill$\square$

\medskip


\section{Two quantifier blocks}\label{two}

We prove part~(i) of Theorem~\ref{upper} in a slightly more general
form, needed also for part~(ii).  We allow a family of systems indexed by strings of length
polynomial in~$N$.  Validity of an index and the coefficients of its
system must be computable from the input and the index in polynomial
time.

\smallskip

\begin{prop}\label{indexed}
For each valid index~$\nu$, consider a system
\begin{equation}\label{eq:indexed}
 A_\nu y \ \le \ B_\nu x+b_\nu\ts,
 \qquad x\in\Z^p,\quad y\in\Z^d\ts,
\end{equation}
where specified rows may be strict.  Assume the dimensions, number
of rows and number of distinct matrices \ts $A_\nu$ \ts are bounded
by constants, the latter after clearing denominators to give
coefficients in~$\OO$.  Deciding whether there exists \ts $x$ \ts
such that no system~\eqref{eq:indexed} has a solution \ts $y$ \ts
belongs to~$\ph$.
\end{prop}

\smallskip

\begin{proof}
Represent an integer \ts $t$ \ts by \ts $z=p_0+t\rho\in\OO$ \ts
with \ts $|z'|\le1/2$, rounding \ts $-t\rho'$ \ts to get~$p_0$.
Conversely \ts $t=(z-z')/\Delta$, where \ts $\Delta=\rho-\rho'$.
Write \ts $X,Y$ \ts for the representatives of \ts $x,y$, adjoining
a first coordinate \ts $1$ \ts to~$X$.

After substitution and multiplication by~$\Delta$, a typical row
becomes
\[
 S(X,Y) \. + \. F'(X',Y') \ \le \ 0\ts,
\]
with forms over~$\OO$.  Choose a uniform integer \ts $M=2^{\mathrm{poly}(N)}$
\ts bounding all coefficient heights and both \ts $|S'(X',Y')|$
\ts and \ts $|F'(X',Y')|$.  If \ts $S<-M$ \ts the row holds, and if
\ts $S>M$ \ts it fails.  Otherwise \ts $S=c$ \ts for some
\ts $c\in\OO$ \ts with \ts $\operatorname{ht}(c)\le M$.
In this case impose \ts $S=c$ \ts and \ts $F'(X',Y')\le -c$,
the latter a conjugate inequality with constant term~$c'$ moved
to the left before conjugating.  Strict rows use the same split.
Each choice takes polynomially many bits.  The possible normals
on \ts $Y,Y'$ \ts come from a constant list, independently of~$c$.

Thus the existence of a counterexample to the proposed \ts $x$ \ts
is the disjunction over the indices and row choices of tests of
type~\eqref{queries}, including the coordinate bounds
\ts $|Y_j'|\le1/2$.  We may enlarge \ts $M$ \ts to clear the constant
denominator in these bounds.  Lemma~\ref{patterns}, retaining the
bounds \ts $|X_j'|\le1/2$ \ts for \ts $j\ge2$, gives a
short \ts $X$ \ts whenever any \ts $X$ \ts avoids all counterexamples.
For such a description of~$X$, any feasible test admits a short
\ts $Y$ \ts by Lemma~\ref{point}, since its right sides use only the
constantly many exponents of~$X$ and zero.

\smallskip

Guess \ts $X$ \ts and check integrality, the constant coordinate and
the bounds on the conjugates.  To refute this guess it suffices to
supply one index, the choices for its rows and a short~$Y$.
All checks take polynomial time in~$N$ by Lemma~\ref{compress},
since \ts $\log M$ \ts is polynomial in~$N$.  This gives the claimed
\ts $\ph$ \ts upper bound.
\end{proof}

\smallskip

For a sentence \ts $\exists x\,\forall y\,\Phi(x,y)$, take the
\defn{disjunctive normal form} of~$\neg\Phi$, i.e., a disjunction
of conjunctions of inequalities.  The number of distinct
inequalities is fixed, so its truth table gives a constant number of
conjunctions in polynomial time.  Apply Proposition~\ref{indexed}
to those conjunctions.  This proves Theorem~\ref{upper}(i).
\hfill$\square$

\medskip


\section{Three blocks and four variables}\label{plane}

Suppose the last block consists of one existential integer.  For fixed
values of the preceding variables, each conjunction in disjunctive
normal form gives an interval, possibly empty or unbounded.  Solve
each row involving the last variable~$z$ \ts for~$z$, obtaining an
upper or lower bound~$L$ \ts affine in the preceding variables.
Its floor and the test for equality to that floor determine the
corresponding integer bound.
For example, \ts $z<L$ \ts gives \ts $z\le\lfloor L\rfloor-1$ \ts
if \ts $L=\lfloor L\rfloor$, and \ts $z\le\lfloor L\rfloor$ \ts otherwise.
Conditions independent of~$z$ are kept as they stand.  Introduce all
the floors universally with guards \ts $h\le L<h+1$ \ts for the
individual bounds~$L$.  Their values are unique, so we can test the
disjunction of integer feasibility conditions under these guards.
This leaves two blocks with a constant number of variables and
inequalities, as required in Theorem~\ref{upper}(i).

\smallskip

To finish Theorem~\ref{upper}(ii) it remains to consider sentences
of the form
\begin{equation}\label{fourform}
 \exists \. t\in\Z\qquad \forall \. q\in\Z\qquad
 \exists \. y\in\Z^2\qquad \Phi(t,q,y)\ts.
\end{equation}
We first locate a possible integer point of a planar region for
all but a constant number of values of~$q$, for each~$t$.

\smallskip

\subsection{A planar bound}
Lengths are Euclidean unless specified otherwise.  A direction is
\defn{rational} if it is parallel to a nonzero integer vector.
An integer vector is \defn{primitive} if its coordinates are
relatively prime.

\smallskip

\begin{lemma}\label{near}
Let \ts $P(t,q)$ \ts be given by a fixed number of linear inequalities
in the plane over~$K$, with normals independent of \ts $t,q\in\Z$ \ts
and right sides affine in~$t,q$.  Strict rows are allowed.  Suppose
the inequalities include restriction to a closed orthant.

In polynomial time one can produce a constant list of affine maps
\ts $v_i(t,q)\in K^2$, a constant list of affine functions
\ts $g_j(t)\in K$, and an integer~$B$ of polynomial bit length
with the following property.  For every~$t$, exclude one nearest
integer to each \ts $g_j(t)$, breaking ties arbitrarily.  For every
other~$q$, if \ts $P(t,q)$ \ts contains an integer point, it contains
one at distance at most~$B$ in the sup norm from some~$v_i(t,q)$.
\end{lemma}

\smallskip

\begin{proof}
List as centers \ts $v_i$ \ts all intersections of nonparallel boundary
lines, including the orthant boundaries, whether feasible or not.
For each line of irrational slope add one more center.  Equate the
two rational components of its equation in the basis \ts $1,\rho$,
using that \ts $t,q$ \ts and the proposed coordinates are integers.
The two rational equations are independent since the direction is
irrational.  Their unique solution is affine in \ts $t,q$ \ts and is
the only possible integer point on that line.

\smallskip

\noindent
\emph{Exceptional values.} \ts
Choose an integer \ts $H\ge100$ \ts of polynomial bit length bounding
the number of lines and the following quantities.
\begin{enumerate}
\item For each coefficient of a coordinate difference between two
listed intersections, bound its absolute value, that of its conjugate,
a positive integer clearing its denominator in~$\OO$, and its reciprocal
in absolute value when nonzero.  Use the same bounds for irrational
slopes after interchanging axes to make their absolute values at most one.
\item For nonparallel lines bound the reciprocal of the sine of their
angle.  Also bound the lengths of primitive integer normals to lines of
rational direction, and the absolute entries of inverses of matrices
with one such normal and one nonparallel original normal as rows.
\end{enumerate}
All bounds can be computed in polynomial time using determinants,
the quadratic norm and the formula for the sine in terms of a determinant
and two lengths.  For rational directions, interchange the axes if
needed, clear the denominator of the slope and take relatively prime
coordinates.

For each coordinate difference \ts $ct+dq+e$ \ts with \ts $d\ne0$,
include \ts $g(t)=-(ct+e)/d$ \ts in our list.  Off the excluded
integers we have \ts $|ct+dq+e|\ge 1/(2H)$.
When \ts $d=0$, every nonzero difference has absolute value at least
\ts $\delta:=H^{-10}$.  For \ts $c=0$ \ts this follows from the
reciprocal bound.  For \ts $c\ne0$ \ts and \ts $|t|>2H^2$ \ts it
follows from \ts $|ct+e|\ge |t|/H-H$.  Otherwise a common denominator
at most \ts $H^2$ \ts and the conjugate bound \ts $3H^3$ \ts give
\ts $|ct+e|\ge 1/(3H^7)$ \ts by the norm, whenever \ts $ct+e\ne0$.
Thus every nontrivial finite edge has length at least~$\delta$.

\smallskip

Suppose \ts $y_*\in P(t,q)\cap\Z^2$.  Discard zero normals and relax
the strict rows.  This gives the closure by interpolation with~$y_*$.
A singleton or a one-dimensional region of irrational direction
is covered by our list of centers.  Put \ts $L:=H^{20}$.
If there are no rays and all edges have length at most~$L$, the
diameter is at most~$HL$, including for a bounded segment.
Otherwise take a segment of length~$L$ starting at a vertex~$v$
along a long edge or a ray.  The orthant excludes lines.

\smallskip

\noindent
\emph{Rational direction.} \ts
Let \ts $n$ \ts be a primitive inward integer normal to the edge.
Put \ts $\beta_*:=n\cdot(y_*-v)\ge0$.  If \ts $\beta_*\le2$, keep
this level, including level zero for a segment or ray of dimension one.
Otherwise choose \ts $0<\beta\le1$ \ts with \ts $n\cdot v+\beta\in\Z$.
Interpolate the chosen segment with \ts $y_*$ \ts using weight
\ts $\beta/\beta_*$ \ts on~$y_*$.  This gives a segment of length
at least \ts $L/2$ \ts at level~$\beta$, satisfying all the strict
rows.  It contains a lattice point since the lattice spacing along
the line is \ts $\|n\|_2\le H$ \ts by primitivity.

We now have a section at a level between zero and two containing
a feasible lattice point.  The section has a finite endpoint since
it contains no line.  Moving along the section, we can choose a
feasible lattice point within one lattice step of this endpoint,
even if the endpoint is excluded.  The endpoint lies on a boundary
line nonparallel to the edge.  Intersecting this line with the
original edge line gives one of our centers.  The level change moves
the intersection by at most \ts $2H$ \ts in each coordinate, by the
inverse matrix bound.

\smallskip

\noindent
\emph{Irrational direction.} \ts
The region now has dimension two.  On the other edge incident to~$v$
take a point at distance \ts $\delta$ \ts from~$v$.  Its altitude over
the long edge is at least \ts $h:=\delta/H$.  In orthonormal coordinates
along the long edge and its inward normal, with origin~$v$, the
triangle formed by this point and the chosen segment contains
\[
 \bigl(L/4,L/2\bigr)\. \times \. \bigl(h/16,h/8\bigr)
\]
in its interior.  Indeed the third vertex has tangential coordinate
of absolute value at most \ts $\delta$ \ts and its weight at these
heights is at most \ts $1/8$.  Every interior point satisfies all
original inequalities.

Reflect and interchange integer axes so the long edge points to
the right with slope \ts $\theta$, \ts $|\theta|\le1$.
For \ts $3L/10<x-v_1<L/3$ \ts the vertical slice between the
indicated normal heights lies in this rectangle.  In fact the
tangential coordinate differs from \ts $\sqrt{1+\theta^2}(x-v_1)$
\ts by at most \ts $h/8$.  The slice is a translate by \ts $\theta x$
\ts of a fixed open interval of length at least \ts $h/16$.

Put \ts $Q:=H^{16}$.  By the pigeonhole principle, followed by
reduction to lowest terms, there are coprime \ts $a,s\in\Z$ \ts with
\[
 1\le s\le Q,\qquad
 \frac{1}{3H^3s} \ \le \ |s\theta-a| \ \le \ \frac{1}{Q}\ts.
\]
The lower bound follows from the norm since \ts $|a|\le2s$,
\ts $|s\theta'-a|\le3Hs$ \ts and a denominator at most~$H$
clears \ts $s\theta-a$.  For any \ts $s$ \ts consecutive integers
starting at~$x_0$, the residues of \ts $\theta x$ \ts modulo one
are within \ts $1/Q$ \ts of the respective points
\ts $\theta x_0+a(x-x_0)/s$ \ts of a translated uniform grid.
Their largest circular gap is at most
\[
 \frac{1}{s} \. + \. \frac{2}{Q}
 \ \le \ \frac{3H^3+2}{Q} \ < \ \frac{h}{16}\ts.
\]
The allowable horizontal interval has length \ts $L/30>Q+1$.
Thus some vertical slice at an integer~$x$ contains an integer
ordinate.  This gives a lattice point within \ts $2L$ \ts of~$v$.
Taking \ts $B:=H^{22}$ \ts works in all cases.
\end{proof}

\smallskip

\subsection{Proof of Theorem~\ref{upper}(ii)}
Apply Lemma~\ref{near} to each conjunction in the disjunctive normal
form of \ts $\Phi$ \ts in~\eqref{fourform}, intersected with each
closed orthant.  Use the maximum of the resulting bounds~$B$,
increased by two.  For every exceptional function~$g_j$ put in the
first existential block a nearest integer \ts $q_j$ \ts and a witness
\ts $y_j$ \ts for \ts $\Phi(t,q_j,y_j)$.  Impose
\ts $|q_j-g_j(t)|\le 1/2$ \ts and these witness conditions directly.
This handles the exceptional integers even if some coincide.

For the other values of~$q$ a solution exists if and only if some
conjunction and one of its centers admit a solution of the form
\[
 y \ = \ r_i+d,\qquad
 r_i \ := \ \lfloor v_i(t,q)\rfloor,\qquad
 d\in\Z^2,\quad \|d\|_\infty\le B\ts,
\]
with coordinatewise floors.  To find a counterexample, seek an
integer \ts $q$ \ts distinct from every \ts $q_j$ \ts together with
all the vectors \ts $r_i$ \ts satisfying their floor guards.
For each conjunction and center we must rule out every offset~$d$
in the box satisfying the residual rows
\[
 A_k d \ \le \ \beta_k(t,q,r_i)
 \qquad \text{or} \qquad
 A_k d \ < \ \beta_k(t,q,r_i)\ts,
\]
where \ts $\beta_k(t,q,r_i):=b_k(t,q)-A_k r_i$ \ts and~$b_k(t,q)$
\ts is the original right side of row~$k$.  Each row retains its
original comparison.

\smallskip

For each row choose \ts $c_k=A_kd_k$ \ts for some \ts $d_k\in\Z^2$
\ts in the box, or \ts $c_k=+\infty$.  For a finite choice impose
\begin{equation}\label{eq:plane-cut}
 \beta_k \ < \ c_k \quad\text{for a weak row},\qquad
 \beta_k \ \le \ c_k \quad\text{for a strict row}.
\end{equation}
As part of the index validity test of Proposition~\ref{indexed},
require that no integer~$d$ in the box satisfy \ts $A_kd<c_k$ \ts
for all finite choices.  This is a polynomial-time test by
Lenstra's theorem~\cite{Len}.  To see why rational coefficients suffice,
use the quadratic norm and the bit bound on~$B$ \ts to compute
\ts $\varepsilon=2^{-\mathrm{poly}(N)}$ \ts such that every nonzero
gap \ts $c_k-A_kd$ \ts has absolute value at least \ts $4\varepsilon$.
Approximate each gap by a rational affine form with error at most
\ts $\varepsilon$ \ts throughout the box, using polynomially many bits.
The desired strict inequality is equivalent on integer points to
requiring this form to be at least \ts $2\varepsilon$.

These conditions certify failure, since by~\eqref{eq:plane-cut}
every solution of the residual rows would pass all the finite tests.
Conversely, if the residual system fails, let \ts $c_k$ \ts be the
least value attained by \ts $A_kd$ \ts in the integer box that violates
the row, or infinity if there is none.  The test \ts $A_kd<c_k$ \ts
now agrees with that row throughout the integer box.  This proves
the converse.

\smallskip

Make these choices for every conjunction and center.  There are
constantly many choices to specify, each of polynomial bit length.
Only the constant terms in~\eqref{eq:plane-cut} vary with the chosen
offsets, since each finite \ts $c_k$ \ts evaluates the original row
on integer data.  Thus denominators can be cleared independently
of the index.  Splitting \ts $q\ne q_j$ \ts into two cases each,
we obtain a family as in Proposition~\ref{indexed} with inner
variables \ts $q$ \ts and the floor vectors~$r_i$.  Violations of
the requirements on the first block alone can be included with unused
inner variables.  The proposition puts~\eqref{fourform} in~$\ph$,
as desired.
\hfill$\square$

\medskip


\section{Finite automata and the space upper bounds}\label{auto}

A \defn{finite automaton} is a finite directed graph whose vertices
are called states and whose edges are labeled by letters of a finite
alphabet.  Some states are initial and some are final.  A word is accepted
if it labels a path from an initial state to a final state.  The automaton
is \defn{deterministic} if it has one initial state and exactly one
outgoing edge per letter at each state.  Otherwise we allow all possible
choices and speak of a \defn{nondeterministic} automaton.

The \defn{subset construction} makes such an automaton deterministic.
After each prefix of the input word, store the set of all states reachable
by reading that prefix.  Start with the set of initial states.  On a
letter take the union of all successors with that label.  A subset
is final if it contains a final state.  Thus \ts $m$ \ts states give
at most \ts $2^m$ \ts subsets, including the empty set.

To represent a tuple, read one digit per variable in parallel.  The
digits for one variable form a \defn{track}.  To \defn{project} away
a block of variables, guess the digits on their tracks.  This introduces
nondeterminism.  For short sentences we save one exponential by counting
the subsets that actually occur after the first projection.

\smallskip

\begin{prop}\label{first}
There is an encoding of signed integers by words on a fixed finite
alphabet with the following property.  For a quantifier-free matrix
\ts $\Phi$ \ts of length~$N$, the relation
\ts $\exists\,y\,\Phi(x,y)$ \ts on tuples of integers has a
nondeterministic finite automaton constructible in time
\ts $2^{O_\alpha(N)}$.  With fixed bounds on the numbers of variables
and inequalities it has a \emph{deterministic} finite automaton
constructible in time \ts $2^{O(N)}$.
\end{prop}

\smallskip

\subsection{An encoding with bounded prefixes}
Use the order~$\OO$ \ts and integer~$R$ \ts from~\eqref{round}.
Choose an integer \ts $H_0>2R+2$ \ts and the alphabet
\[
 \mathcal D\ :=\ \{a\in\OO\ :\ |a|\le H_0\rho+R,\ \ |a'|\le H_0\}\ts.
\]
A word \ts $a_0\cdots a_{k-1}$ \ts has value \ts $Z=\sum_{i<k}a_i\rho^i$
\ts and represents the integer \ts $(Z-Z')/\Delta$, the coefficient
of~$\rho$ \ts in~$Z$.  We read the low digits first.  Every word is
allowed, and zeros may be appended freely.  Both \ts $\rho^{-k}|Z|$
\ts and \ts $|Z'|$ \ts are bounded independently of~$k$, by summing
geometric series.

Call the tracks being projected \defn{hidden} and the others
\defn{visible}.  Only for the first projection, impose on the value~$Y$
\ts of each hidden prefix of length~$k$ \ts the bounds
\begin{equation}\label{cap}
 |Y|\ \le\ H_0\rho^k\,,\qquad |Y'|\ \le\ H_0\ts.
\end{equation}
The point of these bounds is that for \ts $k\ge1$ \ts \emph{every}
\ts $Y\in\OO$ \ts satisfying~\eqref{cap} is the value of a word of
length~$k$ \ts satisfying all earlier bounds as well.
Indeed, for \ts $k=1$ \ts use the digit~$Y$.  For \ts $k>1$ \ts
take \ts $a\in\OO$ \ts whose embeddings approximate
\[
 \bigl(Y/\rho^{k-1},\,\pm H_0/2\bigr)
\]
within~$R$, using~\eqref{round} with \ts $u=1$.  Choose the sign
of~$Y'$ \ts and either sign at zero.  Then \ts $a\in\mathcal D$.
The remainder \ts $Y-\rho^{k-1}a$ \ts has absolute value at most
\ts $R\rho^{k-1}$.  Its conjugate has absolute value at most~$H_0$,
since we subtract quantities of the same sign and magnitudes at most
\ts $H_0$.  Apply induction and append~$a$.

Every integer~$b$ \ts has such a representation.  Take
\ts $Y=p+b\rho$, \ts with \ts $p$ \ts a nearest integer to
\ts $-b\rho'$, \ts and \ts $k$ \ts sufficiently large.
Padding by zeros preserves~\eqref{cap}.

\smallskip

\subsection{Checking one inequality}
Write~$Z$ \ts for the tuple of word values.  As in the proof of
Proposition~\ref{indexed}, write a weak inequality as
\[
 S(Z)\. + \. T'(Z') \ \le\ 0\ts,
\]
with affine forms over~$\OO$.  For an atom of bit length~$\ell$,
the coefficients have height \ts $2^{O_\alpha(\ell)}$.
Since all conjugate word values are bounded, choose an integer
\ts $M_0=2^{O_\alpha(\ell)}$ \ts bounding both \ts $|S'(Z')|$ \ts
and \ts $|T'(Z')|$.  Guess one of the cases
\[
 S<-M_0\,,\qquad S>M_0\,,\qquad
 S=z\quad\text{for some}\quad z\in\OO,\ \ \htf(z)\le M_0\ts.
\]
In the last case we need the sign of \ts $T'(Z')+z$, the conjugate
test for \ts $T+z'$.  Strict inequalities work the same way.
A \defn{branch} specifies one initial choice of case for every atom.
Check the cases and evaluate the Boolean matrix only at the end.
The variable coefficients in the resulting sign tests are independent
of the guessed constants.

For an affine form~$F$ \ts set \ts $v_k=\rho^{-k}F(Z)$ \ts after
\ts $k$ \ts digits.  Write~$\lambda$ \ts for its linear part evaluated at
the next column.  Then
\[
 v_{k+1}\ =\ (v_k+\lambda)/\rho\,,\qquad
 v_{k+1}'\ =\ \rho(v_k'+\lambda')\ts.
\]
Choose an integer \ts $G=2^{O_\alpha(\ell)}$ \ts at least as large as
\[
 H_0\,,\qquad \htf(F(0))\,,\qquad
 \frac{\max|\lambda|}{\rho-1}\,,\qquad
 \frac{\rho\max|\lambda'|}{\rho-1}\ts,
\]
where the maxima are over all possible next columns.
Thus \ts $|v_k|\le G$.  Put \ts $\mathcal G:=\{g\in\OO:\htf(g)\le G\}$.

\smallskip

\noindent
$\circ$\ \ For a first embedding test store the location of~$v_k$
\ts on the ordered grid~$\mathcal G$, distinguishing grid points and
the open intervals between them.  Comparing~$v_{k+1}$ \ts with~$g$
\ts amounts to comparing~$v_k$ \ts with \ts $\rho g-\lambda$.  The latter
threshold has conjugate absolute value at most~$G$.  It is therefore
on the grid or outside \ts $[-G,G]$, \ts where the answer is known.

\smallskip

\noindent
$\circ$\ \ For a second embedding test store~$v_k$ \ts exactly while
\ts $|v_k'|\le G$, \ts and otherwise store which of \ts $v_k'>G$
\ts and \ts $v_k'<-G$ \ts holds.  These two cases persist.  The exact
values belong to the same grid since~$\rho$ \ts is a unit.

\smallskip

Call the data stored for one such test a \defn{register}.
Both procedures give the final signs.  To check~\eqref{cap}, compare
\ts $\rho^{-k}Y$ \ts with \ts $\pm H_0$ \ts and test the conjugate
signs of \ts $Y\pm H_0$.  Delete transitions violating~\eqref{cap}.
No other test discards a path before the end.

The grid has \ts $O(G^2)$ \ts points, which can be enumerated and
sorted by exact arithmetic in~$K$.  Thus the cost per atom, including
the choice of case, is \ts $2^{O_\alpha(\ell)}$ \ts states.  Each
coordinate bound costs a constant.  Taking the product over the atoms
gives \ts $2^{O_\alpha(N)}$ \ts states, since the lengths of the atoms
sum to at most~$N$.

Project the digits of~$y$ \ts nondeterministically.  A witness may
need more digits than the visible word.  Therefore declare a state
final also if it can reach an old final state by reading zero columns
on the visible tracks and arbitrary hidden columns.  This changes
only the final states.  By the representation and padding properties
the resulting language depends solely on the integers represented.
This proves the first assertion of Proposition~\ref{first}.

\smallskip

\subsection{Counting the reachable subsets}
Fix bounds on the numbers of variables and inequalities.  Let~$X$
\ts be the visible values after a prefix of length \ts $k\ge1$.
We claim that membership of an individual state in the reached subset
is a test of Lemma~\ref{patterns} with parameters
\[
 \widetilde X\ :=\ (1,X,\rho^k)\ts.
\]
Their conjugates are uniformly bounded.  The unknowns~$Y$ \ts are the
hidden prefix values in~$\OO$.

Indeed, within the branch of the given state a first embedding register
specifies an equality or interval comparing \ts $F(X,Y)$ \ts with
\ts $\rho^k g$ \ts for at most two grid points~$g$.
A second embedding register prescribes an equality or a strict
inequality comparing \ts $F'(X',Y')$ \ts with \ts $\rho^{-k}g'$.
For the outer ranges use \ts $g=\pm G$.  In the exact case equality
in the second embedding determines the element by injectivity.
Include~\eqref{cap}.  These conditions are also sufficient, since
every such~$Y$ \ts can be realized simultaneously on all hidden tracks
with all prefix bounds satisfied.  The registers at length~$k$ \ts
depend only on~$X,Y$ \ts and the initial branch.

All these tests have a bounded number of rows.  Their normals on
\ts $Y,Y'$ \ts come from a bounded list, independent of the grid
thresholds and the branch constants.  Take \ts $M=2^{O(N)}$ \ts
large enough for all coefficients and include the redundant bound
\ts $\|Y'\|_\infty\le M$.  Lemma~\ref{patterns} bounds the number of
reachable subsets by \ts $M^{O(1)}$, \ts apart from the initial
subset for \ts $k=0$.  Enumerate only reachable subsets by breadth-first
search, using one bit per state to indicate membership in the subset.
Each bit vector has length \ts $2^{O(N)}$.
Even comparing all pairs of these vectors takes singly exponential
time.  This proves Proposition~\ref{first}.\qed

\smallskip

\subsection{Proof of Theorem~\ref{main}}
Negating the sentence if necessary, assume the innermost block is
existential.  Complementing a deterministic automaton amounts to
interchanging final and nonfinal states, since every visible word
is allowed.  Existential projection uses digit choices and the
zero-extension rule above.  Both operations preserve invariance
under change of representation.  Universal projection follows by
duality.  Thus each further elimination needs at most one subset
construction, as in~\cite[$\S$4]{HNP}.

Eliminate the innermost \ts $r-2$ \ts blocks.  In general we start with
an exponential nondeterministic automaton after the first projection
and then determinize it.  For short sentences we start with a
deterministic automaton of singly exponential size.  In both cases
there remain \ts $r-3$ \ts further eliminations.  Hence the number
\ts $m$ \ts of states with two blocks left is bounded by
\[
 \begin{cases}
 E_{r-1}(O_\alpha(N)) & \text{in general}\ts,\\
 E_{r-2}(O(N)) & \text{for short sentences}\ts.
 \end{cases}
\]
The construction time and space obey the same respective bounds.
Indeed, a determinization on~$s$ \ts states gives at most \ts $2^s$
\ts states, and all tables can be built in time polynomial in the
state bound, the alphabet size and~$N$.  The alphabet size is at most
singly exponential throughout.

By duality we may now assume the remaining prefix is \ts $\forall\exists$.
Project the existential block to get an \ts $m$-state nondeterministic
automaton.  The sentence is false exactly when a subset containing no
final state is reachable from the initial subset.  The graph has at
most \ts $2^m$ \ts vertices, each stored in \ts $m$ \ts bits, and one
can compute successors by enumerating letters.  Savitch's algorithm~\cite{Sav}
tests whether two subsets are connected by a directed path of length
at most \ts $2^a$ \ts by enumerating a middle subset and recursively
testing both halves with bound \ts $2^{a-1}$.  For \ts $a=0$ \ts test
equality or a single edge.  Starting at \ts $a=m$ \ts suffices and
requires only \ts $O(m)$ \ts levels, each storing a constant number
of subsets.  Thus the space is polynomial in~$m$ \ts and the stored
tables.  The time is at most \ts $2^{\mathrm{poly}(m+N)}$.
This proves the two space bounds and the time bound in part~(ii).
The lower bounds follow from Section~\ref{period}.\qed

\medskip


\section{Final remarks}

\subsection{Two quantifier blocks}
Conjecture~8.2 in~\cite{HNP} asks whether deciding short two-block
sentences is NP-hard for every quadratic irrational~$\alpha$.
Theorem~\ref{upper}(i) leaves this question open.  Even after
guessing a short description of the first tuple, expanding the
powers in the remaining feasibility test may take exponential time.

\smallskip

\subsection{The number of variables}
What is the complexity of the five-variable problem~\eqref{eq:five}
for \ts $\alpha=\sqrt2$?  We have PSPACE-hardness and membership in
EXPSPACE.  More generally, fix a quadratic irrational and restrict
to short sentences with three blocks.  By Theorems~\ref{hard}
and~\ref{upper}, the minimum number of variables for EXPSPACE-hardness
is between five and eight, unconditionally.

\smallskip

\subsection{Time and space}
For the short sentences in Theorem~\ref{main}(iii) the linear
argument at the top of the space tower is optimal up to a constant
factor.  In part~(i) writing variable indices costs a factor of
\ts $\log N$ \ts in the lower bound.  In both settings the final
reachability test in Section~\ref{auto} costs one more exponential
in the time bound.

\smallskip

\subsection{Two quadratic fields}
Let \ts $\alpha,\beta>0$ \ts be quadratic irrationals in distinct
quadratic fields.  Hieronymi, Manthe and Schulz~\cite{HMS} proved that
a set definable in each of the two separate real structures with
scalar multiplication by~$\alpha$ \ts and by~$\beta$ \ts is already
definable in \ts $(\R,<,+,\Z)$.  It is instructive to allow the two
scalars in the \emph{same} formula.  Since \ts $\beta\notin\Q(\alpha)$,
the numbers \ts $1,\alpha,\beta$ \ts are linearly independent.
Theorem~\ref{thm:indep} now gives undecidability with three blocks
of integer quantifiers.  For instance one can take
\ts $\alpha=\sqrt2$ \ts and \ts $\beta=\sqrt3$.

\vskip.42cm

{\color{blue}
\subsection*{AI disclaimer}
Except for mild editing by the author,
this paper is fully written by ChatGPT-6.3 Astra Pro.  
Except for a few carefully chosen prompts,
the author made no mathematical contribution
to the paper and takes no credit for obtaining them.
{\bf {\em Note:}} When we asked ChatGPT to prove or disprove 
Conjecture~8.2 in \cite{HNP}, to our deepest surprise, 
the agent refused on the grounds that the conjecture was related 
to {\sc IntegerFactoring}.  No explanation or details were provided.  
We find both this connection and the Big Brother attitude rather puzzling.}

\vskip1.1cm

{\footnotesize
\raggedbottom

}

\vskip.5cm

\end{document}